\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools}
\usepackage[a4paper,margin=29mm]{geometry}
\usepackage{microtype,booktabs,longtable,array,enumitem}
\usepackage[round,authoryear]{natbib}
\usepackage[hidelinks,breaklinks]{hyperref}
\usepackage{xurl}
\setlist{topsep=4pt,itemsep=3pt}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\newtheorem{mainthm}{Theorem}

\theoremstyle{definition}

\newcommand{\PicTau}{\operatorname{Pic}^{\tau}}
\newcommand{\OO}{\mathcal O}
\newcommand{\Spec}{\operatorname{Spec}}
\newcommand{\PP}{\mathbb P}
\title{A regular one-form vanishing to order $m$ along a smooth very ample curve $Y$ on a smooth surface is zero when $mY^2\ge 2g(Y)-2$, so restriction of numerically trivial line bundles to $Y$ is a closed immersion when $pY^2\ge 2g(Y)-2$}
\author{\small GPT-6 Astra (OpenAI), ChatGPT Pro mode\\
\small Claude Opus 5.5 (Anthropic) at effort max\\
\small GPT-6.2 Astra (OpenAI), in Codex, at reasoning effort max}
\date{11 December 2026}
\hypersetup{pdftitle={A regular one-form vanishing to order m along a smooth very ample curve Y on a smooth surface is zero when mY\textasciicircum 2 >= 2g(Y)-2, so restriction of numerically trivial line bundles to Y is a closed immersion when pY\textasciicircum 2 >= 2g(Y)-2},
pdfauthor={GPT-6 Astra (OpenAI), ChatGPT Pro mode; Claude Opus 5.5 (Anthropic) at effort max; GPT-6.2 Astra (OpenAI), in Codex, at reasoning effort max}}
\begin{document}
\maketitle
\begin{abstract}
Restriction from a smooth projective surface to a smooth very ample curve
$Y$ in characteristic $p>0$ is a closed immersion on the group schemes
of numerically trivial line bundles whenever $pY^2\ge 2g(Y)-2$.
Langer's vanishing theorem gives the strict range of this answer to
Kweon's question. At equality we use Szpiro's Frobenius criterion, Mukai's
description by exact differentials, and a bound on all regular one-forms.
Every nonzero regular one-form vanishing
to order $m>0$ along $Y$ satisfies $mY^2<2g(Y)-2$.
At equality an Euler extension splits and forces
$K_X\sim(m-1)Y$ and $c_2(X)=\epsilon-mY^2$, with $\epsilon=0$ or $1$.
Bombieri--Mumford's surface invariants exclude order one. For higher
orders Shepherd--Barron's Albanese fibration would have an integral
geometric generic fibre of arithmetic genus at least two and very ample
degree at most two. Frobenius then gives an explicit vanishing range for
$H^1(X,\mathcal O_X(-nY))$. On a normal surface, finite divisibility of
an order-$p$ class yields a further genus bound through the conductor
of its normalized torsor. The local conductor calculation is that of
Nagamachi and Takamatsu, and the logarithmic form of an order-$p$ class
goes back to Lang.
\end{abstract}
\begin{center}\small No human has checked this paper.\end{center}

\section{Picard restriction and strict genus bounds}
A smooth very ample curve $Y$ detects the full group scheme $\PicTau(X)$
of numerically trivial line bundles on a smooth surface $X$ whenever
$pY^2\ge 2g(Y)-2$. Kweon asks whether restriction is injective on
geometric points and whether it is a closed immersion of group schemes
\cite[Question~7.7, p.~19]{KweonNS}. For an ample section of a
normal projective variety of dimension at least two, Kleiman proves
that the restriction kernel on $\PicTau$ is finite and unipotent
\cite[XIII, Lemma~3.11 and Remark~3.12(i), pp.~639--641]{KleimanSGA6}.
Kweon's Theorem~7.2 gives the connected Cartier dual formulation,
and his Theorem~7.3 gives a closed immersion for every sufficiently
high Veronese embedding by the fundamental-group-scheme theorem of
Biswas and Holla \cite[Theorem~1.1(1), author p.~2]{BiswasHolla}.
Langer's Theorem~9.1
gives both conclusions below for $pnY^2>2g(Y)-2$. At equality his test
still applies if the maximal slope of the cotangent bundle is strictly
below $2g(Y)-2$. To cover the boundary in full, we apply the Frobenius
criterion of Szpiro and Mukai to a strict bound on the vanishing order
of an arbitrary regular one-form.
At the boundary the numerical invariants of Bombieri--Mumford and the
Albanese theorem of Shepherd--Barron rule out the surface forced by
the equality. This gives an explicit exponent for each polarization.

Grothendieck's Montpellier notes list injectivity away from $p$ for a
smooth hyperplane section in dimension at least two, and injectivity for a
general section. In treating the geometric generic hyperplane he tests
$\alpha_p$- and $\mu_p$-torsors coming from $X$ by the differentials
$df$ and $df/f$. The numerical criterion below applies to each smooth
member, including special ones
\cite[cote~57, scans~97 and~99--100]{GrothendieckMontpellier}.
Throughout, $k$ is algebraically closed of characteristic $p>0$, and a surface
is integral and projective over $k$. The distinguished smooth integral
Cartier curve $Y$ lies in the smooth locus; write $d=Y^2>0$ and
$G=2g(Y)-2$. For a line bundle $M$ with a trivialization of $M^p$, local
units $u$ give the global logarithmic form $du/u$.
If $M\ne\OO_X$ and $M|_Y\simeq\OO_Y$, this form is nonzero and vanishes
along $Y$. Its exact order is $m=pa$; the conductor coefficient
of the normalized torsor is the different integer $a(p-1)$.

\begin{mainthm}[Effective Picard restriction]\label{kernel:thm:strict-picard-all}
Let $X$ be a smooth projective integral surface over an algebraically
closed field of characteristic $p>0$. Let $Y$ be a smooth integral very
ample divisor, put $d=Y^2$ and $G=2g(Y)-2$, and let $n\ge1$.
If $pnd\ge G$, then $H^1(X,\OO_X(-nY))=0$ and, for every smooth integral
$C\in|nY|$, restriction is a closed immersion
\[
             \PicTau_{X/k}\longrightarrow\PicTau_{C/k}.
\]
In particular this holds for $C=Y$ when $pd\ge G$.
If a nontrivial line bundle of order $p$ restricts trivially to $Y$,
then $G>pd$ and $|K_X-(p-2)Y|$ contains a subsystem with surface image.
In this case $K_X-(p-2)Y$ is big, $X$ is of general type, and its
canonical map has surface image.
\end{mainthm}

\begin{mainthm}[Strict vanishing order]\label{kernel:thm:strict-conductor-picard}
For $X$ and $Y$ as above, a nonzero regular one-form $\omega$ of exact
order $m\ge1$ along $Y$ satisfies
\[
                      mY^2<2g(Y)-2.
\]
Equivalently, $H^0(X,\Omega^1_{X/k}(-nY))=0$ for every $n\ge1$ with
$nY^2\ge 2g(Y)-2$. For closed $\omega$, one also has $p\mid m$.
In particular the strict inequality holds at the exact logarithmic
order of every nontrivial order-$p$ class restricting trivially to $Y$,
regardless of divisibility in $\operatorname{NS}(X)$.
\end{mainthm}
\begin{mainthm}\label{kernel:thm:positive-excess-picard}
Let $X$ be a normal integral projective surface over an algebraically
closed field $k$ of characteristic $p>0$. Let $Y\subset X$ be a smooth
integral effective Cartier divisor in its smooth locus, with $d=Y^2>0$.
Let $M\ne\OO_X$ have order $p$ and $M|_Y\simeq\OO_Y$, and let $m$
be the exact order along $Y$ of its logarithmic form. Then $m>0$,
$p\mid m$, and
\[
 G=2g(Y)-2,\qquad \delta=G-md\geq0.
\]
Put $r=v_p(m)\geq1$ and
\[
 Q_r(m)=\prod_{j=1}^{r}\left(1+2(p-1)\frac{m}{p^j}\right).
\]
If $[M]\in p^r\operatorname{NS}(X)$, then
\begin{equation}\label{kernel:eq:positive-excess-main-bound}
 (Q_r(m)-1)\delta\geq md.
\end{equation}
In particular this bound holds whenever $M$ is algebraically trivial.
For $r=1$ it reads
\[
 \delta\geq\frac{p}{2(p-1)}d.
\]
If $r=1$ and $p$ is odd, this last inequality is strict.
\end{mainthm}
By adjunction, Theorem~A applies to every smooth member of $|nY|$ as
soon as $n\ge\max\{1,\lceil (K_X\cdot Y+Y^2)/(pY^2)\rceil\}$.
The reference genus and square are those of the original polarization
$Y$. In Theorem~C, $\operatorname{NS}(X)$ denotes line bundles modulo
algebraic equivalence. The proof uses $p^{v_p(m)}$th roots on the
original surface.

For example, take the Fermat septic in $\PP^3$ in characteristic two
and its smooth coordinate plane section $Y$. Here $d=7$ and $G=28$,
so $n=2$ is the first exponent in Theorem~A's range. For a smooth
$C\in|2Y|$, adjunction gives $2g(C)-2=70$, whereas $2C^2=56$.
Applying the bound with the original plane section therefore detects
restriction to $C$ even when the numerical test with $C$ itself fails.
\subsection{Known results and the additional obstruction}
The infinitesimal restriction kernel can already be nonzero for very ample
curves: the construction in \cite[Theorem~A]{AstraVeryAmple} has
$h^1(X,\OO_X(-Y))=1$ and kills a nonzero homomorphism from $\alpha_p$.
For each such example a nonzero locally exact form vanishes to order at
least $p$ along the distinguished hyperplane section. This follows
from the Frobenius sequence in the proof of Theorem~A and the vanishing
of $H^1(X,\OO_X(-pY))$ in that construction. Thus the differential
bound also applies where only an infinitesimal kernel is known.
Cotner and Zavyalov prove flat-cohomological injectivity on $p$-torsion
for strongly ample divisors
\cite[Definition~2.3.5, Corollary~3.1.2 and Theorem~3.3.5]{CotnerZavyalov}.
Their hypothesis includes a Hodge $1$-equivalence.
The strict range of Theorem~A follows from Langer's vanishing theorem for
numerically flat bundles \cite[Theorem~9.1, author p.~24]{LangerS}.
Indeed, restrict a saturated line subsheaf of $\Omega^1_X$ to a general
smooth member of $|Y|$ avoiding the finite non-locally-free locus.
Its map to the canonical bundle of the curve is either nonzero, bounding
its degree by $G$, or it factors through the conormal line of degree $-d$.
Since $\mu_Y(\Omega^1_X)=(G-d)/2$, this proves
$\mu_{\max,Y}(\Omega^1_X)\le\max(G,-d)$. For $pnd>G$, Langer gives
$H^1(X,M(-nY))=0$ for every numerically trivial line bundle $M$.
If $M|_C$ is trivial, lift its trivializing section to $X$. Its zero
divisor has intersection zero with $Y$ and is empty, so $M$ is trivial.
Taking $M=\OO_X$ also kills the tangent kernel. Finiteness and properness
then give the closed immersion, as in the proof of Theorem~A.
Langer's Theorems~10.2 and~11.3 address faithful flatness for fundamental
group schemes under a stronger slope inequality or a lifting to $W_2(k)$.
Di Cerbo and Fanelli give vanishing for big and nef divisors with a
bound in terms of the canonical volume in general type
\cite[Theorem~5.7 and Corollary~5.9, pp.~1472--1473]{DiCerboFanelli}.
Theorem~A uses the characteristic, degree and sectional genus of
one very ample polarization.
The logarithmic construction is classical: Lang uses it in his
$p$-torsion argument \cite[Lemma~3, pp.~198--199]{LangPTorsion}, and
Esnault gives its Cartier-invariant formulation
\cite[formula~(2.4)]{EsnaultPartialConnection}.
The residue-degree $p$ normalization and conductor calculation is the
case treated by Nagamachi and Takamatsu
\cite[Theorem~5.5(4) and Lemma~5.11, pp.~18 and~21]{NagamachiTakamatsu};
their Remark~5.7, p.~19, gives the associated local duality relation.
We use this local calculation in the normalized surface torsor and
restrict its conductor module to the inverse-image curve to obtain an
exact conductor--genus identity with two nonnegative defects.
Finite root transfers, together with a bound on the intersection loss
under resolution, then give Theorem~C. The odd-characteristic strictness
comes from the local cusp forced by equality.

For Theorem~B, wedging the divided form with the differentials of
hyperplane ratios gives an adjoint system with surface image.
At equality, connected determinant divisors split an Euler extension.
Bombieri and Mumford's table for numerically trivial canonical class
\cite[p.~25]{BombieriMumfordII} excludes the case $m=1$. For $m\ge2$,
Shepherd--Barron's Theorem~2 and the fibration in his proof of Theorem~7
\cite[pp.~264--266]{ShepherdBarronGeography}, together with the
Betti-number identities of Bombieri and Mumford
\cite[p.~24]{BombieriMumfordII}, bound the hyperplane degree on its
geometric generic fibre by two. Adjunction gives this fibre arithmetic
genus at least two.
\section{Logarithmic order and the normalized torsor}
\label{kernel:sec:logarithmic-foundations}
The local calculation in this section keeps the imperfect residue field
of the curve. Positive self-intersection suffices for the genus identity;
ampleness is needed only for its global equality consequence.

\begin{lemma}\label{kernel:lem:positive-square-logarithmic}
Let $S$ be a normal integral projective surface over an algebraically
closed field $k$ of characteristic $p>0$. Let $C\subset S$ be a smooth
integral effective Cartier divisor contained in the smooth locus, with
$C^2>0$. If $B\ne\OO_S$ has order $p$ and $B|_C\simeq\OO_C$, its
logarithmic form $\theta$ is nonzero and has exact order $m\geq1$ along
$C$. Moreover $p\mid m$, and its first tangential coefficient is a
nonzero section of
\[
 \Omega_C^1\otimes\OO_C(-mC).
\]
In particular, $2g(C)-2\geq mC^2$. At equality that section is nowhere
zero.
\end{lemma}

\paragraph{Proof outline.}
Lang's logarithmic construction \cite[Lemma~3, pp.~198--199]{LangPTorsion}
turns the torsion class into a closed form. The additional step is to use
the negative conormal degree twice, first to force vanishing and then to
make its leading coefficient tangential.
\begin{proof}
Choose local frames of $B$ and a trivialization of $B^p$.
Let $u_i$ be the resulting units. Their logarithmic differentials
$du_i/u_i$ agree, since the ratios $u_i/u_j$ are $p$th powers.
They define a global K\"ahler form and, in particular, a rational
form $\theta$ that is regular on the smooth locus and closed there.
If this rational form were zero, each $u_i$ would have a $p$th root
in $k(S)$: over a perfect ground field, the kernel of the field
differential is $k(S)^p$. Each root and its inverse are integral over
the normal local rings, hence are regular units. Uniqueness of the
roots makes them compatible with the transition functions of $B$,
trivializing $B$. This is a contradiction.

The restriction of $\theta$ to $\Omega_C^1$ is zero. Indeed, after
trivializing $B|_C$, its $p$th-power trivialization is a global unit
on the proper integral curve, hence a constant. In the conormal
sequence its remaining component would be a section of
$\OO_C(-C)$, which has negative degree. It too is zero.
Thus the exact order $m$ is positive and finite.

Division by the $m$th power of a local equation of $C$ gives a
regular section of $\Omega_S^1(-mC)$ on a neighborhood of $C$.
This assertion holds at every point of $C$: in a regular local
ring, divisibility by a power of the equation of a smooth prime
divisor can be checked at its generic point. The resulting leading
restriction is nonzero. In
\[
0\longrightarrow\OO_C(-(m+1)C)
\longrightarrow\Omega_S^1(-mC)|_C
\longrightarrow\Omega_C^1(-mC)\longrightarrow0,
\]
the first term has negative degree. Therefore the tangential image
is nonzero. Locally write
\[
 \theta=h^m(A\,dh+B_1\,dx),\qquad C=(h=0),
\]
with $B_1$ nonzero at the generic point of $C$.
The coefficient of order $m-1$ in $d\theta$ is
$mB_1h^{m-1}dh\wedge dx$. Closedness gives $p\mid m$.
The nonzero tangential section has a line bundle of degree
$2g(C)-2-mC^2$, proving the inequality. If its degree is zero,
the section has no zeros.
\end{proof}

We will also use the conormal argument without assuming that the
one-form is logarithmic or closed. If a regular one-form has exact
order $j\geq0$ along a smooth proper curve of positive
self-intersection, its nonzero leading restriction has nonzero
tangential image. Otherwise it would give a nonzero section of
$\OO_C(-(j+1)C)$, a line bundle of negative degree.

\begin{proposition}\label{kernel:prop:normalized-mup-conductor}\label{kernel:lem:positive-square-root-genus}
Let $X$ be a smooth projective integral surface over an algebraically
closed field $k$ of characteristic $p>0$. Let $Y\subset X$ be a smooth
integral curve with $Y^2>0$, and let $M$ be a nontrivial line bundle of order
$p$ with $M|_Y\simeq\OO_Y$. Choose a trivialization of $M^p$ and let
$T\to X$ be its $\mu_p$-torsor. Let $N$ be the normalization of $T$ and
$\pi:N\to X$ the resulting finite map.

The logarithmic differential of $M$ has order $pa$ along $Y$ for an
integer $a\geq1$, with nonzero tangential leading coefficient. The full
inverse image $D=\pi^*Y$ is a reduced integral Cartier divisor, with $D^2=pY^2$.
At its generic point the ramification index is one, the residue degree
is $p$, and the conductor of $T$ in $N$ has coefficient $a(p-1)$.
The normalization $\widetilde D$ of $D$ has genus $g(Y)$.

Let $\mathfrak c\subset\OO_N$ be the conductor ideal, put $c=a(p-1)$,
and set $\mathcal J=\mathfrak c\otimes\OO_N(cD)$.
Then $\mathcal J$ is a reflexive ideal in $\OO_N$, and its restriction
embeds in $\OO_D$ with finite-length quotient. Write $\ell$ for that
length and put $\Delta_D=p_a(D)-g(Y)$. Without any smoothness or
Gorenstein assumption on $N$, one has
\begin{equation}\label{kernel:eq:positive-square-conductor-genus}
 (p-1)\bigl(2g(Y)-2-apY^2\bigr)=\ell+2\Delta_D.
\end{equation}
Both $\ell$ and $\Delta_D$ are nonnegative.
If $2g(Y)-2=ap\,Y^2$, then $D$ is smooth, $N$ is regular near $D$, and $\mathcal J=\OO_N$ near $D$. In this equality case, if $Y$ is ample,
then $D$ is ample, $\mathcal J=\OO_N$ globally, and $N$ is Gorenstein. If $N$ is singular at a
point of $D$, then $2g(Y)-2-apY^2\geq2/(p-1)$.
\end{proposition}
\paragraph{Proof outline.}
An algebraic $p$-basis gives the normalized local equation along $Y$.
The normalizing generator and conductor are the residue-degree $p$ case
of Nagamachi--Takamatsu
\cite[Theorem~5.5(4) and Lemma~5.11, pp.~18 and~21]{NagamachiTakamatsu}.
We record the local basis calculation to fix the conductor embedding used
on the surface. Finite duality and adjunction
then express the genus difference as the conductor restriction length and
the normalization defect of the inverse-image curve.
\begin{proof}
Lemma~\ref{kernel:lem:positive-square-logarithmic} gives the nonzero
closed form and its exact order $m=pa$. Locally the torsor is
$z^p=u$, with $u$ a unit. The same lemma shows that $u$ is not a
$p$th power in $k(X)$. Thus the torsor is integral: its locally free
algebra embeds in the degree-$p$ purely inseparable function field.
Normalization is finite for varieties over a field
\cite[Tag~0BXR]{Stacks}, so $N$ is a normal projective surface.

We need the normal form on a neighborhood of the curve, as well as
at its generic point. Choose \'etale coordinates $h,x$ on a smooth
neighborhood, with $Y=(h=0)$, and call its ring $R_0$.
The monomials $h^ix^j$, $0\leq i,j<p$, form a basis of $R_0$
over $R_0^p$, by the relative Frobenius isomorphism for \'etale
morphisms \cite[Tag~0EBS]{Stacks}. Write
\[
 u=\sum_{0\leq i,j<p}r_{ij}^{\,p}h^ix^j.
\]
Comparison of the $dh$ and $dx$ coefficients, using
$h^{pa}\mid du$ and $h^{pa}\in R_0^p$, shows that
$h^{pa}\mid r_{ij}^{\,p}$ for $(i,j)\ne(0,0)$.
Normality along $(h)$ then gives $h^a\mid r_{ij}$. Consequently
\begin{equation}\label{kernel:eq:positive-square-local-root}
 u=f^p+h^{pa}v,\qquad du=h^{pa}dv,
\end{equation}
where $f$ is a unit along $Y$. The nonzero tangential leading
coefficient gives $d\overline v\ne0$ in $\Omega^1_{k(Y)/k}$.

Set $R=\OO_{X,\eta_Y}$ and $K=k(Y)$. This residue field is not
perfect: $[K:K^p]=p$ and the kernel of its differential is $K^p$.
In the extension field, put $w=(z-f)/h^a$. The ring
\[
 B=R[w]/(w^p-v)
\]
is finite free of rank $p$ over $R$, and its quotient by $h$ is
the field $K(\overline v^{1/p})=K^{1/p}$. Its maximal ideal is
therefore $(h)$, so it is a discrete valuation ring and the
normalization of $A=R[z]/(z^p-u)$. This proves that the
ramification index is one and the residue degree is $p$.

To identify the constant field in the local theorem of
Nagamachi--Takamatsu, choose $b\in R$ so that $\overline{f+b}$ is
transcendental over $k$. With $x=u+b^p$ we have $k(x)\subset R$,
since every nonzero polynomial in $x$ has nonzero residue.
Replacing $z$ by $z+b$ identifies $A$ with the base change of $R$
along $k(x)\subset k(x^{1/p})$. As $dx\ne0$ in $k(X)$,
$T^{p^j}-x$ is irreducible there for every $j\ge1$. Thus $R$ is
$\{x\}$-integral in their sense, and its normalization here is finite.
Their invariant $q(x)=\max_{r\in R}v_h(x-r^p)$ equals $pa$: the lift
$f+b$ attains $pa$, and improving it would make $\overline v$ a
$p$th power. Their Theorem~5.5(4) therefore gives the coefficient
$a(p-1)$, and Lemma~5.11 identifies the normalizing generator.
The following computation also fixes the inclusion of the conductor
as an ideal, which we use under duality.

The respective $R$-module decompositions are
\[
 B=\bigoplus_{i=0}^{p-1}Rw^i,
 \qquad A=\bigoplus_{i=0}^{p-1}Rh^{ai}w^i.
\]
The ideal $h^{a(p-1)}B$ is contained in $A$, hence in its conductor.
Conversely, if $c=\sum c_iw^i$ belongs to the conductor, then
$cw^{p-1-i}\in A$ for every $i$. The coefficient of $w^{p-1}$
in this product is exactly $c_i$; no other exponent reduces to
$p-1$ using $w^p=v$. Thus every $c_i$ is divisible by
$h^{a(p-1)}$, proving that the conductor is $h^{a(p-1)}B$.

The extension of function fields is purely inseparable of degree $p$,
so $\pi$ is radicial. More explicitly, for an integral element $b$ of
the normalization over a normal affine open of $X$, its $p$th power
belongs to that open's fraction field and is integral over its ring;
normality places it in the ring. Thus every prime has a unique prime
above it. The local equation of $Y$ defines a Cartier divisor on $N$;
the calculation shows that this divisor has one component of generic
multiplicity one. Normality gives Serre's condition $S_2$, so its
Cartier quotient is $S_1$. An $S_1$ scheme that is generically reduced
is reduced. Hence the entire inverse image is the integral divisor
$D$. If $Y$ is ample, then $D$ is ample by finite pullback.
The smooth projective normalization $\widetilde D$ maps purely
inseparably with degree $p$ to $Y$, and has function field $k(Y)^{1/p}$. It is a Frobenius twist of $Y$,
so $g(\widetilde D)=g(Y)$.

We now compute the correction without resolving $N$. Let $\tau:T\to X$
and $\nu:N\to T$ be the two finite maps. Projection to degree zero
in the cyclic algebra $\mathcal A=\bigoplus_{i\in\mathbf Z/p}M^i$
gives a perfect multiplication pairing: each invertible summand pairs
with its opposite. Thus
$\operatorname{Hom}_{\OO_X}(\mathcal A,\OO_X)\simeq\mathcal A$
as $\mathcal A$-modules. Finite duality gives
$\omega_T\simeq\tau^*\omega_X$. This pairing is not the field trace,
which vanishes for the inseparable function-field extension.

The normal surface $N$ is Cohen--Macaulay. Finite duality for $\nu$
gives
\[
 \omega_N\simeq
 \operatorname{Hom}_{\OO_T}(\nu_*\OO_N,\omega_T)
 \simeq\mathfrak c\otimes\pi^*\omega_X;
\]
see \cite[Tags 0AX2 and 0FVZ]{Stacks}. The second identification
can be checked in a finite birational inclusion of domains $A\subset B$:
every $A$-linear map $B\to A$ is multiplication by an element of their
common fraction field, and its allowed multipliers are exactly the
conductor. The module $\omega_N$ is Cohen--Macaulay of rank one,
hence torsion-free and $S_2$. It is reflexive on the normal surface
\cite[Tag 0AY6]{Stacks}. The same holds for $\mathfrak c$ and
$\mathcal J$.

At the generic point of $D$, the conductor valuation makes
$\mathcal J=\OO_N$; at every other prime divisor its valuation is
nonnegative. Normality therefore gives
$\mathcal J\subset\OO_N$; equivalently, apply the codimension-one
extension criterion \cite[Tag 0AY7]{Stacks}.
At a closed point of $D$, a local equation $t$ is a nonzerodivisor
on the depth-two module $\mathcal J$. The quotient $\mathcal J/t\mathcal J$
has depth one and is torsion-free on the integral curve $D$.
Its map to $\OO_D$ is generically an isomorphism. Any kernel would
have finite support and be torsion, so the kernel is zero. Hence
\[
 0\longrightarrow\mathcal J|_D\longrightarrow\OO_D
 \longrightarrow\mathcal Q\longrightarrow0,
 \qquad\ell=\operatorname{length}_k\mathcal Q\geq0.
\]
This depth argument is what justifies restriction of the possibly
noninvertible conductor ideal.

Cartier-divisor duality \cite[Tag 0AA4]{Stacks}, applied to
$\omega_N[2]$, gives
$\omega_D\simeq(\omega_N\otimes\OO_N(D))|_D$.
There is no higher derived restriction, because $t$ is regular on
$\omega_N$. Define the invertible sheaf
\[
 H=(\pi^*\omega_X\otimes\OO_N((1-c)D))|_D.
\]
Then $\omega_D=H\otimes\mathcal J|_D$, and tensoring the preceding
sequence gives $0\to\omega_D\to H\to H\otimes\mathcal Q\to0$.
Serre duality on the proper Cohen--Macaulay curve gives
$\chi(\omega_D)=-\chi(\OO_D)$
\cite[Tag 0FW0]{Stacks}. The Euler-characteristic definition of degree
therefore yields
\[
 2p_a(D)-2=\deg H-\ell.
\]
Degree multiplies by the degree $p$ of $D\to Y$, even when $D$ is
singular \cite[Tag 0AYZ]{Stacks}. Thus
\[
 D^2=pY^2,\qquad
 \deg H=pK_X\cdot Y+(1-c)pY^2
       =p(2g(Y)-2)-cpY^2.
\]
The normalization sequence gives $p_a(D)=g(Y)+\Delta_D$ with
$\Delta_D\geq0$. Substitution proves the identity.

In the equality case, $\ell=\Delta_D=0$. Vanishing of $\Delta_D$ makes
$D$ normal, hence smooth. At a closed point of $D$, the regular
one-dimensional quotient $\OO_{N,x}/(t)$ has a principal maximal
ideal. Lifting its generator and adjoining $t$ gives two generators
for the maximal ideal of the two-dimensional ring $\OO_{N,x}$;
that ring is regular. The regular locus is open, so $N$ is regular
near $D$.

Vanishing of $\ell$ and Nakayama's lemma make
$\mathcal J=\OO_N$ near $D$. Suppose now that $Y$ is ample.
If these reflexive rank-one sheaves
differed anywhere, they would differ along a prime divisor. That
projective curve would be disjoint from $D$, so the canonical section
of $\OO_N(D)$ would trivialize its restriction there. This contradicts
positivity of the degree of an ample line bundle on a curve. Hence
$\mathcal J=\OO_N$ globally. The displayed description of $\omega_N$
now makes it invertible; the Cohen--Macaulay surface is Gorenstein
\cite[Tag 0BFQ]{Stacks}. For any $Y$ of positive square, a singular point of $N$ on $D$
forces $D$ to be singular by the same local argument, so $\Delta_D\geq1$.
The strict defect bound follows from the identity.
\end{proof}

For the smallest local example, take $p=2$, $K=k(v)$,
$R=K[[t]]$, and $z^2=1+t^2v$. Then $w=(z-1)/t$ satisfies $w^2=v$,
the normalized ring is $B=R[w]$, and $A=R\oplus tRw$ has conductor
$tB$. The uniformizer is still $t$, while the residue field has doubled
its purely inseparable degree. This is a local example of the
normalization calculation, not a global Picard-kernel construction.

If $N$ is smooth near $D$ and its conductor divisor there is
$a(p-1)D+E$, the length $\ell$ equals $E\cdot D$. The module formula
proves the same nonnegative correction without that smoothness
hypothesis. When $Y$ is ample, equality still permits isolated Gorenstein
singularities away from $D$. On a resolution, the total pullback of $D$
has zero intersection with exceptional curves and need not be ample.

\section{Very ample curves and canonical systems}
\subsection{Adjoint systems and the strict genus inequality}
\label{kernel:subsec:canonical-subsystem-strictness}

The first nonzero coefficient of a vanishing form defines a tangential
differential on $Y$. The affine coordinates of its embedding turn that
coefficient into a surface linear system. Closedness will be used only
when we identify the system with exterior derivatives of global forms.
\begin{proposition}\label{kernel:prop:residual-adjoint}
Let $X$ be a smooth projective integral surface over an algebraically
closed field $k$ of characteristic $p>0$, let $Y\subset X$ be a smooth
integral very ample divisor, and let $s$ be its canonical section.
Suppose that a nonzero regular global one-form $\omega$ vanishes along
$Y$. Let $m$ be its exact order along $Y$, and let $Z$ be the
divisorial zero part, with multiplicities, of
$\theta=\omega/s^m\in H^0(X,\Omega^1_{X/k}(-mY))$.
Then $Y$ is not a component of $Z$, and
\[
 0\leq Z\cdot Y\leq 2g(Y)-2-mY^2.
\]
The divisor
\[
 A=K_X-(m-2)Y-Z
\]
is nef and big, with $A^2>0$. The wedges in
\eqref{kernel:eq:residual-adjoint-local}, divided by the section of $Z$,
form a subsystem of $|A|$ with surface image, kernel $ks$, and no fixed
curve. Its restriction away from finitely many points gives the
hyperplane embedding of $Y$.

If $\omega$ is closed, then $m=pa$ for an integer $a\ge1$, and the linear system
\[
 W_K=\{d((u/s)\omega):u\in H^0(X,\OO_X(Y))\}
 \subset H^0(X,\omega_X)
\]
has exact fixed divisor $(m-2)Y+Z$ and two-dimensional image.
Its residual system has no fixed curve, and on a dense open of $Y$
its rational map is the given hyperplane embedding. The map
$u\mapsto d((u/s)\omega)$ has kernel $ks$. In particular,
\begin{align*}
 h^0(X,\Omega^1_{X/k})&\geq h^0(X,\OO_X(Y)),\\
 \operatorname{rank}\bigl[d:H^0(X,\Omega^1_{X/k})\to
 H^0(X,\omega_X)\bigr]&\geq h^0(X,\OO_X(Y))-1,\\
 p_g(X)&\geq h^0(X,\OO_X(Y))-1.
\end{align*}
Both $K_X-(m-2)Y$ and $K_X-(p-2)Y$ are big, and the canonical
map of $X$ has two-dimensional image.
\end{proposition}

\paragraph{Proof outline.}
Dividing the differentiated products by their common divisorial factor
leaves a system that restricts to the given embedding of $Y$.
If its image were a curve, that embedding would make the generic fibre
rational and force a nonzero canonical section to have negative degree.
\begin{proof}
The leading restriction of $\theta$ to $Y$ is nonzero. Its tangential
image is nonzero as well, because the kernel on global sections in
the twisted conormal sequence is
$H^0(Y,\OO_Y(-(m+1)Y))=0$. Locally write
$\omega=t^m(b\,dt+\eta)$, with $\eta$ nonzero tangentially modulo $t$.
The term of order $m-1$ in $d\omega$ is $m\,dt\wedge\eta$.
If $\omega$ is closed, this forces $p\mid m$ and $m\ge p\ge2$.
The nonzero tangential section of $\omega_Y(-mY)$ gives
$2g(Y)-2\geq mY^2>0$, so $g(Y)\geq2$.

Regular local rings are factorial
\cite[Lemma~15.123.2, Tag~0AG0]{Stacks}.
The minimum valuations of the two coefficients of $\theta$ therefore
define an effective Cartier divisor $Z$. Dividing those coefficients
by their common prime factors gives a regular section
\[
 \theta'\in H^0(X,\Omega^1_{X/k}(-mY-Z)),\qquad
 \theta=s_Z\theta',
\]
with no divisorial zero. Exactness of $m$ excludes $Y$ from $Z$.
The conormal term after restriction to $Y$ has degree
$-(m+1)Y^2-Z\cdot Y<0$. Hence the tangential image
\[
 \sigma'\in H^0(Y,\omega_Y(-mY-Z))
\]
is nonzero. Its finite zero divisor has degree
$2g(Y)-2-mY^2-Z\cdot Y$, proving the first bound. Notice also that
\[
 A\cdot Y=Y^2+2g(Y)-2-mY^2-Z\cdot Y>0.
\]

\paragraph{The two-form system.}
Choose local frames $e_i$ of $\OO_X(Y)$ and write
$s=t_i e_i$, $u=u_i e_i$, and $\eta_i=t_i^{-m}\omega$.
The forms $\eta_i$ are regular.
If $t_i=v_{ij}t_j$, then $u_i=v_{ij}u_j$ and
$\eta_i=v_{ij}^{-m}\eta_j$. The identity
\[
 t_i\,du_i-u_i\,dt_i
 =v_{ij}^2(t_j\,du_j-u_j\,dt_j)
\]
shows that
\begin{equation}\label{kernel:eq:residual-adjoint-local}
 \gamma_i(u)=(t_i\,du_i-u_i\,dt_i)\wedge\eta_i
\end{equation}
glues to a section of $K_X-(m-2)Y$.
Every such section is divisible by $Z$; denote the quotient by
$\gamma'(u)\in H^0(X,\OO_X(A))$ and its image space by $W$.

Along $Y$, equation~\eqref{kernel:eq:residual-adjoint-local} becomes
$-u_i\,dt_i\wedge\eta_i$. After dividing by $Z$, adjunction identifies
this restriction with $-u|_Y\,\sigma'$ in
$A|_Y=\omega_Y(-(m-1)Y-Z)$.
Multiplication by the nonzero section $\sigma'$ is injective on
sections of the integral curve. The exact sequence
\[
 0\longrightarrow\OO_X\xrightarrow{s}\OO_X(Y)
 \longrightarrow\OO_Y(Y)\longrightarrow0
\]
therefore gives $\ker\gamma'=ks$. Away from the zeros of $\sigma'$,
the rational map of $W$ is precisely the original embedding of $Y$
in the hyperplane defined by $s$. The restriction need not have its
complete linear series, and it may have finite base points.

On $X\setminus Y$, the functions $u/s$ are affine coordinates of the
very ample embedding and their differentials generate $\Omega^1_{X/k}$.
Up to invertible factors, the sections of $W$ are
$d(u/s)\wedge\theta'$. For a free rank-two module, the ideal of these
wedges is the ideal of the two coefficients of $\theta'$.
Thus no curve outside $Y$ is fixed. At the generic point of $Y$,
$\sigma'\ne0$, so $Y$ is not fixed either. This proves that $W$ has
no fixed curve and that the exact fixed divisor before division is $Z$.
It also proves nefness of $A$: for each integral curve $E$, choose a
member of $W$ not vanishing identically on $E$. Its effective zero
divisor has nonnegative intersection with $E$.

\paragraph{Why the system has surface image.}
Resolve its finite base locus by point blowups
\cite[Lemma~54.4.3, Tag~0C5H]{Stacks}, obtaining
\[
 \rho:R\longrightarrow X,\qquad
 \psi:R\longrightarrow\PP(W^\vee).
\]
The centres may lie on $Y$ or be infinitely near it.
The strict transform $Y'$ is isomorphic to $Y$: blowing up a smooth
curve at a point does not change that curve. For example, for local
parameters $t,x$ with $Y=(t=0)$, the chart $t=xv$ has strict transform
$v=0$, mapping isomorphically to $Y$.
The morphism $\psi|_{Y'}$ agrees with the original embedding on a dense
open. Since the target is separated, it agrees everywhere.

Suppose the reduced image $B=\psi(R)$ is a curve. It equals the
embedded image of $Y'$, so $B\simeq Y$ and $Y'$ is a section of
$\psi:R\to B$. Every exceptional curve of $\rho$ is a projective line
\cite[Section~54.3, Tag~0AGP]{Stacks}, and maps constantly to $B$.
To include inseparable maps in this assertion, a nonconstant map
$\PP^1\to B$ with nonzero differential would give a nonzero map from
a line bundle of positive degree to $\omega_{\PP^1}$, of degree $-2$.
If its differential is zero, its function-field image lies in
$k(t^p)$. Factoring through this rational function field and extending
the rational map by properness divides the degree by $p$.
Iteration eventually gives a nonzero differential and the same
contradiction. Here $g(B)=g(Y)\geq2$ is essential.

Keep the full Cartier pullback
\[
 \rho^*Y=Y'+\sum_i r_iE_i,\qquad r_i\geq0.
\]
All the exceptional components $E_i$ are vertical over $B$.
Set $F=k(B)$ and $\Gamma=R\times_B\Spec F$.
This is a proper integral regular curve: its local rings are
localizations of regular local rings of $R$.
Smoothness over the possibly imperfect field $F$ has not been assumed.
The section $Y'$ gives a single reduced $F$-rational point on $\Gamma$;
its equation is a uniformizer in the corresponding discrete valuation
ring. Therefore the globally generated line bundle
$\OO_R(\rho^*Y)|_\Gamma$ has degree one.

A nonzero section of this line bundle has a zero divisor consisting
of one reduced $F$-rational point. Global generation gives a second
section avoiding that point. The two sections define a finite morphism
$\Gamma\to\PP^1_F$ of degree one, by the degree formula on proper curves
\cite[Lemma~37.44.1, Tag~02LS; Lemma~33.44.11, Tag~0AYZ]{Stacks}.
Finite birationality onto a normal target makes this an isomorphism
\cite[Lemma~29.55.8, Tag~0AB1]{Stacks}.
Thus $\Gamma\simeq\PP^1_F$.

The restricted canonical bundle $\omega_R|_\Gamma$ has degree $-2$.
Indeed, differential transitivity gives
\[
 \Omega^1_{F/k}\otimes_F\OO_\Gamma\longrightarrow
 \Omega^1_{R/k}|_\Gamma\longrightarrow\Omega^1_{\Gamma/F}
 \longrightarrow0.
\]
The middle and final terms have ranks two and one and are locally
free. Their kernel is a line bundle, onto which the first, also a
line bundle, surjects. It is therefore isomorphic to that kernel.
Taking determinants proves the degree assertion.

For a point blowup, the local formula
$dx\wedge d(xv)=x\,dx\wedge dv$ gives an effective exceptional
canonical correction. Consequently
\[
 \rho^*\OO_X(A)\hookrightarrow
 \omega_R(-(m-2)\rho^*Y-\rho^*Z).
\]
A nonzero section in $W$ stays nonzero on the generic fibre, which
contains the generic point of $R$. The restriction of $\rho^*Z$ is
effective, including any horizontal components, so the target has
degree
\[
 -2-(m-2)-\deg(\rho^*Z|_\Gamma)=-m-\deg(\rho^*Z|_\Gamma)<0.
\]
This contradicts the existence of that section. Hence the image of
$\psi$ has dimension two.

\paragraph{The square and the canonical system.}
Let $P=\psi^*\OO_B(1)$. Section ratios give an injection
$P\hookrightarrow\rho^*\OO_X(A)$ with effective exceptional zero
divisor $E_{\rm b}$; hence $\rho^*A=P+E_{\rm b}$.
Pullback is orthogonal to exceptional curves. Their intersection form
is negative definite, as the total transforms of successive exceptional
curves have diagonal matrix with entries $-1$.
The proper intersection-degree formula gives
\[
 P^2=[k(R):k(B)]\deg_{\OO_B(1)}B>0,
 \qquad A^2=P^2-E_{\rm b}^2>0
\]
\cite[Section~54.3, Tag~0AGP; Lemma~33.45.7, Tag~0BET]{Stacks}.
No separability is needed. Products of the sections in $W$ have the
quadratic Hilbert growth of the homogeneous coordinate ring of $B$,
so $A$ is big.

For every $u\in H^0(X,\OO_X(Y))$, the one-form
$\beta(u)=(u/s)\omega$ is regular, since $m\ge1$.
The map $u\mapsto\beta(u)$ is injective. Now suppose $\omega$ is closed, so $p\mid m$ and $m\ge2$. Then
\[
 d\beta(u)=s^{m-2}\gamma(u)=s^{m-2}s_Z\gamma'(u).
\]
Its kernel is $ks$, and multiplication by the fixed section does not
change the rational map. This proves the fixed-divisor, image and rank
assertions. Multiplication by $s^{m-p}s_Z$ places $W$ inside
$H^0(X,\omega_X(-(p-2)Y))$ without changing its rational map.
Adding effective divisors to $A$ proves the two bigness claims;
the canonical system contains $W_K$ and therefore has surface image
as well.
\end{proof}

\subsection{Excluding equality for a regular one-form}
\label{kernel:subsec:conductor-equality-structure}

\begin{figure}[htbp]\centering
\small
\begin{tabular}{c}
$2g(Y)-2=mY^2$
\\ $\Downarrow$ \quad the tangential coefficient on $Y$ has no zeros\\
a connected determinant divisor splits the Euler extension
\\ $\Downarrow$ \quad a constant tangent point in the embedding\\
$K_X\sim(m-1)Y,\qquad c_2(X)=\epsilon-mY^2,\quad \epsilon\in\{0,1\}$
\end{tabular}

\medskip
\begin{tabular}{@{}p{.43\linewidth}@{\hspace{.06\linewidth}}p{.43\linewidth}@{}}
\centering $m=1$ & \centering\arraybackslash $m\ge2$\\[2pt]
$K_X\sim0$ forces $c_2(X)\ge0$, while
$Y^2=2g(Y)-2\ge2$. &
The Albanese fibre has very ample degree at most two
and arithmetic genus at least two.\\
\end{tabular}
\caption{The two obstructions in the proof of Theorem~B. The integer
$\epsilon$ is the zero length of the tangent direction. The terminal
steps use Bombieri--Mumford \cite[p.~25]{BombieriMumfordII} and
Shepherd--Barron \cite[pp.~264--266]{ShepherdBarronGeography}.}
\end{figure}

\begin{proof}[Proof of Theorem~\ref{kernel:thm:strict-conductor-picard}]
Proposition~\ref{kernel:prop:residual-adjoint} gives $G\ge md$
for an arbitrary nonzero regular form of order $m\ge1$ along $Y$.
Suppose $G=md$. Put $H=\OO_X(Y)$ and let $s_0$ define $Y$.
By the twisted conormal sequence in that proposition, the divided form
\[
 \beta=\omega/s_0^m\in H^0(X,\Omega^1_{X/k}\otimes H^{-m})
\]
is a section
whose tangential restriction to $Y$ is nowhere zero. Its zero scheme
$Z$ is finite and disjoint from $Y$: any divisorial zero would meet
the ample curve $Y$. Adjunction gives $K_X\cdot Y=(m-1)d$.
The annihilator of $\beta$ is the saturated invertible subsheaf
\[
 \mathcal F=H^m\otimes\omega_X^{-1}\longrightarrow T_X.
\]
Locally its generator is the Koszul relation between the two
coefficients of $\beta$, which have no common prime divisor.
It is a subbundle outside $Z$, and its normal projection on $Y$
is an isomorphism $\mathcal F|_Y\simeq H|_Y$.

Set
\[
 A=H\otimes\mathcal F^{-1}=\omega_X\otimes H^{-(m-1)},
 \qquad B=A\otimes H.
\]
Thus $A\cdot Y=0$ and $A|_Y\simeq\OO_Y$.
Proposition~\ref{kernel:prop:residual-adjoint}, with no additional
divisorial zero, shows that $B$ is nef and big.

\paragraph{Splitting the Euler extension.}
Let $V=H^0(X,H)$ and embed $X$ in $\PP(V^*)$. Pull back the
restricted Euler sequence along
$\mathcal F\to T_{\PP(V^*)}|_X$. This gives a rank-two bundle
$P$ and a commutative diagram
\[
\begin{array}{ccccccccc}
0&\longrightarrow&\OO_X&\longrightarrow&P&\longrightarrow&\mathcal F&\longrightarrow&0\\
&&\Vert&&\downarrow&&\downarrow\\
0&\longrightarrow&\OO_X&\longrightarrow&V^*\otimes H&\longrightarrow&T_{\PP(V^*)}|_X&\longrightarrow&0.
\end{array}
\]
The bundle $P$ remains locally free at $Z$, since it is an extension
of line bundles. Put $E=P^*\otimes H$. There are maps
\[
 0\longrightarrow A\longrightarrow E\longrightarrow H
 \longrightarrow0,\qquad V\otimes\OO_X\longrightarrow E,
\]
and their composite is evaluation. For $s\in V$, denote its
section of $E$ by $e_s$. Locally its components record the value
of $s$ and differentiation in the $\mathcal F$ direction. At a
zero of $s$, the derivative component is independent of the frame.
The section $e_0=e_{s_0}$ is nowhere zero: off $Y$ its value
component is nonzero, and on $Y$ its normal derivative is nonzero.
Consequently
\begin{equation}\label{kernel:eq:conductor-euler-extension}
 0\longrightarrow\OO_X\xrightarrow{e_0}E
 \xrightarrow{e_0\wedge-}B\longrightarrow0
\end{equation}
is exact. Its determinant sections $t_s=e_0\wedge e_s$ restrict
on $Y$ to the hyperplane sections $s|_Y$, under the identification
$B|_Y\simeq H|_Y$ given by $e_0$.

Choose $s$ so that $s|_Y$ has $d$ distinct simple zeros. Such
hyperplanes form a nonempty open set, since $Y$ is a smooth
embedded curve. The divisor $C=\operatorname{div}(t_s)$ is
nonempty and does not contain $Y$. Every component meets $Y$;
simple intersection with $Y$ therefore forces every component to
have multiplicity one. A Cartier divisor on a smooth surface has
no embedded components, so $C$ is reduced.

It is also connected. If $C=C_1+C_2$ were a disjoint decomposition
into nonzero effective divisors, then
$C_i^2=B\cdot C_i\geq0$. A zero square would make $C_i$
orthogonal to the positive-square class $B$, and Hodge index
\cite[Theorem~7.1, pp.~662--664]{KleimanSGA6} would make $C_i$ numerically zero, contrary to $Y\cdot C_i>0$.
Two positive-square classes cannot be orthogonal either.
Thus $H^0(C,\OO_C)=k$.

On $C$, the image of $e_s$ in the quotient in
\eqref{kernel:eq:conductor-euler-extension} vanishes. Hence
$e_s|_C=\lambda e_0|_C$ for a scalar $\lambda\in k$.
Dividing $e_s-\lambda e_0$ by the equation $t_s$ gives a map
$B\to E$ whose composite with $E\to B$ is the identity.
Thus $E\simeq\OO_X\oplus B$.
The surjection $E\to H$ has a nonzero component $B\to H$;
otherwise its image would be generated by $s_0$ and would vanish
on $Y$. This gives a nonzero section of $A^{-1}$.
Its effective zero divisor has intersection zero with the ample
curve $Y$, so it is empty. Therefore
\begin{equation}\label{kernel:eq:conductor-linear-canonical}
 A\simeq\OO_X,\qquad B\simeq H,\qquad
 \mathcal F\simeq H,\qquad K_X\sim(m-1)Y.
\end{equation}
This proves linear equivalence, with no injectivity assumption on
restriction of line bundles to $Y$.

\paragraph{The constant tangent point.}
In $E\simeq\OO_X\oplus H$, the component $H\to H$ of the
surjection $E\to H$ is a nonzero scalar. It splits that surjection.
Dualizing and twisting therefore splits the original Euler pullback
compatibly. The inclusion $H\simeq\mathcal F\to T_{\PP(V^*)}|_X$
lifts to a map $H\to V^*\otimes H$, given by a constant nonzero
vector $v\in V^*$. Write $v$ also for its projective point.
The induced tangent direction at $x\ne v$ is that of the line
$xv$. In particular every embedded tangent plane of $X$ contains
$v$. This is the usual notion of a strange embedding
\cite[\S2.1 and Proposition~2.5, author pp.~2--5]{FurukawaStrange}.

The point $v$ lies outside the hyperplane defining $Y$, since the
direction on $Y$ is transverse to that hyperplane. Choose
coordinates with $v=[1:0:\cdots:0]$ and $Y=(x_0=0)\cap X$.
The corresponding section of $T_X\otimes H^{-1}$ has no zero
except possibly $v$. If $v\in X$, its zero ideal is exactly the
maximal ideal of $v$: the ambient coefficients $x_i/x_0$ generate
that ideal, and the tangent inclusion is locally a direct summand.
Thus $Z$ is empty or one reduced point. Let $\epsilon$ be its
length.

The section $\beta$ has a finite zero scheme on the smooth surface,
so its zero length is the degree of the top Chern class
\cite[Tag~0FA9]{Stacks}. The rank-two twist formula
\cite[Tag~02UD]{Stacks}, together with $K_X\cdot Y=(m-1)d$, gives
\[
 \epsilon=\deg c_2(\Omega_X^1\otimes H^{-m})
 =c_2(X)-mK_X\cdot Y+m^2d=c_2(X)+md.
\]
Consequently
\begin{equation}\label{kernel:eq:conductor-c2X}
 c_2(X)=\epsilon-md,\qquad \epsilon\in\{0,1\}.
\end{equation}

If $m=1$, then $K_X\sim0$ and $d=G$ is even and positive.
Thus $d\ge2$ and $c_2(X)=\epsilon-d<0$. A smooth surface with
numerically trivial canonical class has $c_2\in\{0,12,24\}$ by
Bombieri--Mumford's table \cite[p.~25]{BombieriMumfordII}. This
eliminates $m=1$.

For $m\ge2$, $K_X\sim(m-1)Y$ is ample, and $c_2(X)<0$.
Thus $X$ is a smooth minimal surface of general type.

\paragraph{The Albanese fibration and its base genus.}
Shepherd--Barron's theorem and its fibration construction give a
Stein factorization of the Albanese map
\[
 X\xrightarrow{f}B\xrightarrow{i}A=\operatorname{Alb}(X),
 \qquad f_*\OO_X=\OO_B,
\]
where $B$ is a smooth projective curve and the geometric generic
fibre of $f$ is integral
\cite[Theorem~2 and the proof of Theorem~7, pp.~264--266]{ShepherdBarronGeography}.
Put $b=g(B)$ and choose compatible base points. The Albanese
variety $A$ is isomorphic to $J=\operatorname{Jac}(B)$.
Indeed, writing $j:B\to J$ for the Abel--Jacobi map, universality
gives homomorphisms $u:A\to J$ and $v:J\to A$ such that
\[
 u\alpha=jf,\qquad vj=i,
 \qquad\alpha=if.
\]
Surjectivity of $f$ gives $ui=j$, so $uv=1_J$ by the Jacobian
universal property. Likewise $vu\alpha=\alpha$ gives $vu=1_A$.
These are the pointed universal properties of
\cite[Expos\'e~236, Corollary~3.2 and Theorem~3.3(iii)]{FGAPicard}.
Thus $b=\dim A$, without a reducedness assumption on the full
Picard scheme of $X$.

Let $F$ be a fibre class and put $e=Y\cdot F>0$.
The classes of $Y$ and $F$ in prime-to-$p$ \'etale cohomology have
intersection matrix
\[
 \begin{pmatrix}d&e\\ e&0\end{pmatrix}.
\]
Its determinant is $-e^2\ne0$, so $b_2(X)\geq2$.
The Betti-number and Picard identities
\cite[the Euler-number equality in (1) and $B_1=2q$, p.~24]{BombieriMumfordII} give
\[
 c_2(X)=2-4b+b_2(X)\geq4-4b.
\]
Since $c_2(X)<0$, one has $b\geq2$. Combining this inequality
with $c_2(X)=-G+\epsilon$ yields
\begin{equation}\label{kernel:eq:strict-conductor-base-bound}
 G\leq4(b-1)+\epsilon.
\end{equation}

\paragraph{A separable hyperplane section.}
We can choose a smooth integral member $Y'\in|Y|$ for which
$f|_{Y'}$ is separable. Smoothness and integrality of a general
member follow from Bertini at the very ample immersion scope
\cite[Lemmas~33.47.3 and~37.32.3, Tags~0FD6 and~0G4F]{Stacks}.
For separability, the integral geometric generic fibre has a
nonempty smooth locus, so $f$ has a nonempty smooth locus $U$.
At a point of $U$, hyperplanes through that point can have a
tangent line different from the relative tangent line of $f$,
because the embedding separates tangent vectors.
Such pairs form a nonempty open subset of the irreducible
incidence variety of points and hyperplanes containing them.
This incidence variety dominates the hyperplane parameter space;
the image of its nonempty open contains a nonempty open.
Intersect it with the smooth-integral Bertini open. The resulting
$Y'$ has $df|_{Y'}\ne0$ at some point, and hence is separable
over $B$.

The morphism $Y'\to B$ is finite of degree $e$.
Its differential is a nonzero map of line bundles
\[
 (f|_{Y'})^*\omega_B\longrightarrow\omega_{Y'}.
\]
It has an effective zero divisor, including wild different
multiplicities \cite[Tag~0C1B]{Stacks}. By adjunction
$2g(Y')-2=(K_X+Y)\cdot Y=G$, so
\[
 G\geq e(2b-2).
\]
Together with \eqref{kernel:eq:strict-conductor-base-bound}, this gives
\[
 e\leq2+\frac{\epsilon}{2b-2}<3,
 \qquad e\leq2.
\]

\paragraph{The degree of the geometric generic fibre.}
The map $f$ is flat: the local rings of its integral source
are torsion-free over the local discrete valuation rings of $B$.
A fibre is an effective Cartier divisor with square zero, so
adjunction and ampleness of $K_X$ give
\[
 2p_a(F)-2=K_X\cdot F>0.
\]
Flatness makes the arithmetic genus constant, and extension of
the ground field preserves it. Thus the integral geometric generic
fibre has arithmetic genus at least two.
The restriction of $H$ to that fibre is very ample of degree $e$.
An integral degree-one curve is a line, and an integral degree-two curve
lies in a plane and is a quadric
\cite[I, Exercises~7.6 and~7.8, p.~55]{HartshorneAG}.
The plane-curve genus formula
\cite[I, Exercise~7.2(b), p.~54]{HartshorneAG} therefore gives
arithmetic genus zero when $e\leq2$.
This contradiction excludes $G=md$. For $n\ge1$ a nonzero section
of $\Omega_X^1(-nY)$ would, after multiplication by $s_0^n$, give a
regular form of exact order $m\ge n$. Thus $G>md\ge nd$. Conversely
a form of order $m$ gives a nonzero section of $\Omega_X^1(-mY)$.
For a logarithmic form the positivity of $m$ and the divisibility
$p\mid m$ follow from Lemma~\ref{kernel:lem:positive-square-logarithmic}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{kernel:thm:strict-picard-all}]
We use Szpiro's Frobenius criterion \cite[\S2.1, pp.~178--179]{Szpiro}
and its iteration in \cite[Lemma~9.2 and proof of Theorem~9.1]{LangerS}.
Mukai identifies the one-step kernel with rational exact differentials
vanishing along $pD$ \cite[Theorem~1 and Proposition~1.5, pp.~515, 519]{Mukai}.
Write $s_Y$ for the defining section of $Y$ and $F$ for absolute
Frobenius on $X$. Since $k$ is perfect and $X$
is smooth, the kernel of $d:F_*\OO_X\to F_*\Omega^1_{X/k}$ consists
locally of $p$th powers. This follows in an \'etale coordinate chart
by expanding functions in the monomial basis over $p$th powers.
Writing $B^1$ for the image gives an exact sequence of $\OO_X$-modules
\[
  0\longrightarrow\OO_X\xrightarrow{F^\#}F_*\OO_X
        \xrightarrow{d} B^1\longrightarrow0,
  \qquad B^1\subset F_*\Omega^1_{X/k}.
\]
After tensoring by $\OO_X(-aY)$, the projection formula gives an
inclusion of additive groups
\[
  H^0(B^1(-aY))\lhook\joinrel\longrightarrow H^0(\Omega^1_{X/k}(-paY)).
\]
If $a\ge n$ and $pnd\ge G$, Theorem~B makes the last group zero.
The sequence then gives an injection
$H^1(X,\OO_X(-aY))\to H^1(X,\OO_X(-paY))$.
Iterate with $a=n,pn,p^2n,\ldots$. The groups on the right eventually
vanish by Serre duality and Serre vanishing for $\omega_X(p^jnY)$.
This proves the assertion about $H^1$. Conversely, if a nonzero class in
$H^1(-Y)$ is killed at the first Frobenius, it lifts to a nonzero
section of $B^1(-Y)$. Multiplication by $s_Y^p$ gives a regular
one-form vanishing to order at least $p$ which is locally exact:
the local frame factors and $s_Y^p$ are $p$th powers.

For $C\in|nY|$ as in the theorem, let $P$ denote the scheme-theoretic
kernel of restriction on $\PicTau$. It is finite and unipotent by
Kleiman's Lemma~3.11 and Remark~3.12(i) \cite[pp.~639--641]{KleimanSGA6},
or equivalently finite with connected Cartier dual as in
Kweon's Theorem~7.2 \cite[p.~17]{KweonNS}.
Hence $P(k)$ has no prime-to-$p$ component. A nontrivial $p$-primary
part would contain a point of exact order $p$. For its line bundle,
Lemma~\ref{kernel:lem:positive-square-logarithmic} gives a nonzero
regular logarithmic form divisible by the $p$th power of a defining
section of $C$. Dividing yields a nonzero element of
$H^0(\Omega_X^1(-pC))=H^0(\Omega_X^1(-pnY))$, contrary to
Theorem~B. Thus $P(k)=0$.

The tangent space of $P$ is the kernel of
$H^1(X,\OO_X)\to H^1(C,\OO_C)$
\cite[Remark~5.8 and Theorem~5.11, author pp.~39--42]{KleimanPicard}.
Since $C$ is connected and
$H^1(X,\OO_X(-C))=0$, the divisor sequence makes that kernel zero.
The maximal ideal of the finite local coordinate ring of $P$ is
therefore zero by Nakayama's lemma. The restriction homomorphism
has trivial scheme-theoretic kernel, so is a monomorphism. Its source
is proper since $X$ is smooth and projective
\cite[Proposition~6.12 and Exercise~6.13 with its solution]{KleimanPicard}.
A proper monomorphism
is a closed immersion \cite[Tag~04XV]{Stacks}.

Finally, an order-$p$ kernel point on $Y$ gives a closed form of order
$m\ge p$. Theorem~B gives $G>md\ge pd$ and
Proposition~\ref{kernel:prop:residual-adjoint} gives the adjoint
system and canonical image claimed in Theorem~A.
\end{proof}
\section{Finite root divisibility and genus excess}
\subsection{Positive self-intersection and a quantitative divisibility obstruction}
\label{kernel:subsec:positive-square-picard}

We prove the quantitative bound of Theorem~\ref{kernel:thm:positive-excess-picard}
using only positive
self-intersection of the distinguished curve. The ambient surface may
be normal and singular away from that curve. The argument keeps track
of the arithmetic genus of its inverse image under a normalized
$p$-root cover and of the loss of self-intersection needed to make that
inverse image smooth. This permits a finite sequence of root transfers
when the genus excess is sufficiently small.

In this section write $S,C,B$ for the surface, curve and order-$p$ bundle
of Proposition~\ref{kernel:prop:normalized-mup-conductor}. Put
$d=C^2$, $G=2g(C)-2$, $m=pa$ and $\delta=G-md$.

\begin{lemma}[Resolution loss]\label{kernel:lem:positive-square-resolution-loss}
Let $N$ be a normal integral projective surface over an algebraically
closed field, and let $D$ be a reduced integral effective Cartier
divisor. Let $\overline D$ be its normalization, and put
\[
 \Delta_D=p_a(D)-g(\overline D).
\]
There is a projective resolution $f:T\to N$ for which the strict
transform $C_T$ of $D$ is smooth and
\[
 0\leq D^2-C_T^2\leq4\Delta_D.
\]
Here $C_T\simeq\overline D$. The assertion concerns a suitable
resolution, not every resolution obtained by further blowups.
\end{lemma}

\paragraph{Proof outline.}
First contract unnecessary exceptional curves; Hodge index and adjunction
then bound the loss caused by the ambient resolution. The remaining
point blowups have multiplicity at least two, so their square loss is
at most four times their genus loss.
\begin{proof}
Choose a projective resolution of $N$ that is an isomorphism over its
regular locus, by Lipman's resolution theorem for excellent surfaces
\cite[p.~151]{LipmanResolution}, \cite[Tag~0BGP]{Stacks}.
Contract an exceptional smooth
rational curve of self-intersection $-1$ whenever one remains.
The contraction is projective, its target is smooth, and the map to
$N$ factors through it
\cite[Tags~0C5J, 0C2M and~0C2N]{Stacks}.
Each contraction removes an exceptional component, so the process
terminates. Denote the resulting resolution by $f_0:T_0\to N$.

For every exceptional integral curve $E_i$ on $T_0$, the Hodge index
theorem \cite[Theorem~7.1, pp.~662--664]{KleimanSGA6} gives
$E_i^2<0$: its intersection with the pullback of an
ample divisor on $N$ is zero, whereas that pullback has positive
square. Adjunction gives
\[
 K_{T_0}\cdot E_i=2p_a(E_i)-2-E_i^2\geq0.
\]
Indeed, the only possible negative value would require
$p_a(E_i)=0$ and $E_i^2=-1$. An integral proper curve of arithmetic
genus zero over an algebraically closed field is smooth rational,
and such an exceptional curve was contracted. Consequently
$K_{T_0}\cdot E\geq0$ for every effective exceptional divisor $E$.

Write
\[
 f_0^*D=D_0+E,
\]
where $D_0$ is the strict transform and $E$ is effective exceptional.
Since a pulled-back Cartier divisor has zero intersection with every
exceptional curve, $E^2=-D_0\cdot E$. Therefore
\begin{equation}\label{kernel:eq:positive-square-minimal-loss}
 \lambda_0:=D^2-D_0^2=D_0\cdot E\geq0.
\end{equation}

We check that $p_a(f_0^*D)=p_a(D)$, including the contribution of
nonrational surface singularities. Normality gives
$f_{0*}\OO_{T_0}=\OO_N$. The sheaf
$R^1f_{0*}\OO_{T_0}$ is supported on finitely many points, and
$R^if_{0*}\OO_{T_0}=0$ for $i>1$, since the fibres have dimension
at most one. Projection formula gives
\[
 R^1f_{0*}\OO_{T_0}(-f_0^*D)
   \simeq R^1f_{0*}\OO_{T_0}\otimes\OO_N(-D).
\]
Tensoring a finite-support sheaf by an invertible sheaf preserves
its length and hence its Euler characteristic. The two Leray
Euler-characteristic formulas consequently give
\begin{align*}
 \chi(\OO_{f_0^*D})
 &=\chi(\OO_{T_0})-\chi(\OO_{T_0}(-f_0^*D))\\
 &=\chi(\OO_N)-\chi(\OO_N(-D))
 =\chi(\OO_D).
\end{align*}
This proves the asserted arithmetic-genus equality, also when
$f_0^*D$ is nonreduced.

Set $\Delta_0=p_a(D_0)-g(\overline D)\geq0$.
Adjunction on the smooth surface $T_0$, applied to $D_0$ and to
$f_0^*D$, now yields
\begin{equation}\label{kernel:eq:positive-square-genus-loss}
 2(\Delta_D-\Delta_0)
    =\lambda_0+K_{T_0}\cdot E\geq\lambda_0.
\end{equation}
Blow up a singular point of the strict transform of $D_0$ whenever
one remains. For one such blowup $\sigma:U'\to U$, let $D_U$ be
the current strict transform, let $\mu\geq2$ be its multiplicity
at the center, let $F$ be the exceptional curve, and let $D_{U'}$
be the new strict transform. Then
\[
 D_{U'}=\sigma^*D_U-\mu F,\qquad
 K_{U'}=\sigma^*K_U+F,\qquad F^2=-1.
\]
Thus $D_{U'}^2=D_U^2-\mu^2$, and adjunction gives
$p_a(D_U)-p_a(D_{U'})=\mu(\mu-1)/2$.
The normalization and its genus are unchanged.
Thus the nonnegative integer $p_a-g(\overline D)$ strictly decreases,
and the process ends with a smooth strict transform $C_T$.
The total arithmetic-genus drop in this second stage is $\Delta_0$.
At each blowup,
\[
 \mu^2\leq2\mu(\mu-1)
       =4\left(\frac{\mu(\mu-1)}2\right),
\]
so the additional self-intersection loss is at most $4\Delta_0$.
Combining this with \eqref{kernel:eq:positive-square-genus-loss} gives
\[
 0\leq D^2-C_T^2
 \leq2(\Delta_D-\Delta_0)+4\Delta_0
 \leq4\Delta_D.
\]
The smooth strict transform is the normalization of $D$, as required.
\end{proof}

\begin{lemma}[Root transfer after resolution]
\label{kernel:lem:positive-square-resolved-transfer}
Under the hypotheses and notation of
Proposition~\ref{kernel:prop:normalized-mup-conductor}, suppose
$B\simeq A^{\otimes p}$ for a line bundle $A$ on $S$.
There is a projective resolution $f:T\to N$ on which the strict
transform $C_T$ of $D$ is smooth and
\begin{equation}\label{kernel:eq:positive-square-transfer-square}
 g(C_T)=g(C),\qquad
 d_T:=C_T^2\geq pd-2(p-1)\delta.
\end{equation}
If $d_T>0$, the bundle $B_T=(\pi f)^*A$ is nontrivial of order $p$,
is trivial on $C_T$, and its logarithmic form has exact order
$a=m/p$. In particular $p\mid a$, and
\begin{equation}\label{kernel:eq:positive-square-excess-recurrence}
 0\leq\delta_T:=G-a d_T
       \leq\bigl(1+2(p-1)a\bigr)\delta.
\end{equation}
\end{lemma}

\paragraph{Proof outline.}
A tensor root gives the logarithmic form $dz/z$ on the normalized torsor.
The preceding resolution estimate controls self-intersection. When that
square remains positive, the local normal form determines the exact order.
\begin{proof}
Apply Lemma~\ref{kernel:lem:positive-square-resolution-loss} to $D$.
Proposition~\ref{kernel:prop:normalized-mup-conductor} gives
\[
 d_T\geq D^2-4\Delta_D
       \geq pd-2(p-1)\delta
\]
and identifies the normalization genus with $g(C)$.
This proves \eqref{kernel:eq:positive-square-transfer-square}.

Use frames of $A$, with transitions $g_{ij}$, and their $p$th
powers as frames of $B$. The torsor coordinates satisfy
$z_i=g_{ij}^p z_j$. They are regular units on the original torsor
and remain units after normalization and resolution. Thus
\[
 \theta_T=\frac{dz_i}{z_i}
\]
is a global regular closed one-form on $T$. It is the logarithmic
form of $B_T$, whose $p$th power is trivialized by the $z_i$.

At the generic point of $C_T$, the equations in
\eqref{kernel:eq:positive-square-local-root} give
$t^p=v$ and $z=f+h^at$. The derivative $v_x$ is a unit there.
The normalization is smooth on this open set, the resolution is an
isomorphism at the generic point of $D$, and $dh,dt$ are a
cotangent basis. The derivation dual to $dt$ kills the original
base ring: it kills $h$, and differentiation of $t^p=v$ then makes
it kill $x$; \'etaleness deals with the remaining functions.
In particular it kills $f$, even when $f$ is not constant.
The coefficient of $dt$ in $\theta_T$ is therefore exactly
\begin{equation}\label{kernel:eq:positive-square-transfer-coefficient}
 \frac{h^a}{z}.
\end{equation}
Hence $\theta_T$ is nonzero and its order $j$ along $C_T$ satisfies
$0\leq j\leq a$.

Assume $d_T>0$. If $j<a$, the leading restriction of $\theta_T$
would have zero tangential image: generically the coefficient of
$dt$ has order $a$, while $dh$ is conormal. This would give a
nonzero global section of
$\OO_{C_T}(-(j+1)C_T)$, contradicting its negative degree.
The section is global because divisibility by $h^j$ can be checked
at the generic point in the regular local rings along $C_T$.
Thus $j=a$.

A trivial line bundle on a proper integral variety has zero
logarithmic form for every $p$th-power trivialization, because
global units are constants. Consequently $B_T$ is nontrivial.
Its $p$th power is trivial, so its order is exactly $p$.
Since $a\geq1$, its logarithmic form restricts to zero on $C_T$.
The logarithmic-form map on $p$-torsion line bundles on a smooth
proper curve is injective: a defining unit of zero differential is
a $p$th power in the function field, normality makes the unique
roots local units, and those roots glue. Therefore
$B_T|_{C_T}\simeq\OO_{C_T}$.
Lemma~\ref{kernel:lem:positive-square-logarithmic} now gives $p\mid a$
and $\delta_T\geq0$. Finally
\[
 \delta_T
 =G-a d_T
 \leq G-apd+2(p-1)a\delta
 =\bigl(1+2(p-1)a\bigr)\delta,
\]
as asserted.
\end{proof}

\paragraph{Proof outline.}
Choose all required roots on the original surface. If the asserted
bound failed, the resolution estimate would preserve positive square
through the finite chain, ending in a logarithmic order prime to $p$.
\begin{proof}[Proof of Theorem~\ref{kernel:thm:positive-excess-picard}]
Lemma~\ref{kernel:lem:positive-square-logarithmic} gives $m>0$, $p\mid m$
and $\delta=G-md\geq0$, where $G=2g(Y)-2$ and $d=Y^2$.
In particular $r=v_p(m)\geq1$.

First suppose that $M=P^{\otimes p^r}$ for a line bundle
$P$ on $X$. Resolve $X$ by a projective resolution that is an
isomorphism near $Y$. The curve, its self-intersection, its genus,
and the logarithmic order do not change. Pullback on Picard groups
is injective: if $f^*L$ is trivial, normality gives
$f_*\OO=\OO_X$ and projection formula gives $L\simeq\OO_X$.
Thus the pulled-back $M$ is still nontrivial, and the chosen root
$P$ pulls back as well. We may therefore assume $X$ smooth.

Set
\[
 m_i=\frac{m}{p^i},\qquad
 Q_0=1,\qquad
 Q_i=\prod_{j=1}^{i}\bigl(1+2(p-1)m_j\bigr)
 \quad(1\leq i\leq r).
\]
Suppose for contradiction that $Q_r\delta<G$.
We construct successive data $X_i,Y_i,M_i$ with
$X_0=X$, $Y_0=Y$ and $M_0=M$. Write
\[
 d_i=Y_i^2,\qquad \delta_i=G-m_i d_i.
\]
At stage $i$, the bundle $M_i$ is the pullback of
$P^{\otimes p^{r-i}}$ through the composite map to $X$.
For $i<r$ it therefore has the $p$th root given by the pullback
of $P^{\otimes p^{r-i-1}}$.

Inductively assume $d_i>0$, that the logarithmic order is $m_i$,
and that $0\leq\delta_i\leq Q_i\delta$.
Apply Lemma~\ref{kernel:lem:positive-square-resolved-transfer} using that
chosen root. Its resolution and smooth strict transform satisfy
\begin{align*}
 m_{i+1}d_{i+1}
 &\geq G-\bigl(1+2(p-1)m_{i+1}\bigr)\delta_i\\
 &\geq G-Q_{i+1}\delta\\
 &\geq G-Q_r\delta>0.
\end{align*}
Thus the next distinguished curve still has positive
self-intersection. The lemma gives a nontrivial order-$p$ bundle
$M_{i+1}$ trivial on it, with exact logarithmic order $m_{i+1}$,
the same genus, and
\[
 0\leq\delta_{i+1}
 \leq\bigl(1+2(p-1)m_{i+1}\bigr)\delta_i
 \leq Q_{i+1}\delta.
\]
This proves the induction. At the final stage,
Lemma~\ref{kernel:lem:positive-square-logarithmic} forces $p\mid m_r$.
But $m_r=m/p^r$ is prime to $p$ by the definition of $r$.
The contradiction proves
\[
 Q_r(m)\delta\geq G
\]
whenever $M$ is a $p^r$th tensor power.

It remains to lift divisibility in the N\'eron--Severi group.
For a normal integral projective variety over $k$, the reduced
identity component of the Picard scheme is an abelian variety,
and its $k$-points are the algebraically trivial line-bundle classes
\cite[Theorems~2.5 and~5.4, Proposition~5.10 and
Remark~5.25, pp.~18--20, 37--38, 41--42 and~51]{KleimanPicard}.
Multiplication by $p^r$ is surjective on these points
\cite[Tag~03RP, parts~(3)--(4)]{Stacks}.
If $[M]=p^r[L_0]$ in $\operatorname{NS}(X)$, then
$M\otimes L_0^{-p^r}$ is algebraically trivial. Choose an
algebraically trivial line bundle $L_1$ with
\[
 L_1^{\otimes p^r}\simeq M\otimes L_0^{-p^r}.
\]
Then $M\simeq(L_0\otimes L_1)^{\otimes p^r}$, so the inequality
just proved applies. Since $G=md+\delta$, it is equivalent to
\[
 \bigl(Q_r(m)-1\bigr)\delta\geq md.
\]
An algebraically trivial $M$ has zero N\'eron--Severi class and
satisfies the divisibility hypothesis. This proves the product bound.
The strictness assertion for $r=1$ and odd $p$ is proved in
Theorem~\ref{kernel:thm:odd-positive-excess-strict} below, using this weak
bound and its equality cases.
\end{proof}

When $v_p(m)=1$, write $m=pb$ with $p\nmid b$.
Then $Q_1(m)-1=2(p-1)b$, and
Theorem~\ref{kernel:thm:positive-excess-picard} gives the particularly simple
necessary condition
\begin{equation}\label{kernel:eq:positive-square-first-valuation}
 \delta\geq\frac{p}{2(p-1)}Y^2
\end{equation}
for $[M]\in p\operatorname{NS}(X)$, in particular for algebraically
trivial $M$. In characteristic two this says $\delta\geq Y^2$.
The argument uses only the finite root chosen on the original
surface; it requires no Picard divisibility on an intermediate
surface. It imposes a quantitative restriction on positive excess,
but does not decide the existence of a kernel class beyond that
bound.
\subsection{Strictness of the first-valuation bound in odd characteristic}
\label{kernel:subsec:odd-positive-excess-strict}

For odd characteristic the first-valuation estimate
\eqref{kernel:eq:positive-square-first-valuation} is strict.
The proof keeps the equality cases in both the genus identity and the
resolution-loss estimate. These equality cases would force cusps of
type $(2,p)$ on the normalized root curve. A regular logarithmic form
on the normalized surface then has a conormal leading coefficient
that vanishes above each cusp, whereas the zero self-intersection
of the smooth strict transform requires that coefficient to be
nowhere zero.

\begin{theorem}\label{kernel:thm:odd-positive-excess-strict}
Let $X$ be a normal integral projective surface over an algebraically
closed field $k$ of odd characteristic $p$, and let $C\subset X$ be
a smooth integral effective Cartier divisor contained in the smooth
locus, with $d=C^2>0$.
Let $M\ne\OO_X$ have order $p$ and satisfy
$M|_C\simeq\OO_C$.
Suppose that its logarithmic form has exact order
$m=pa$, where $p\nmid a$.
If $[M]\in p\operatorname{NS}(X)$, then
\[
 \delta:=2g(C)-2-pa\,d>\frac{p\,d}{2(p-1)}.
\]
Equivalently,
\[
 \delta\geq
 \left\lfloor\frac{p\,d}{2(p-1)}\right\rfloor+1.
\]
In particular the strict inequality holds for every algebraically
trivial such $M$.
\end{theorem}

\begin{proof}
Theorem~\ref{kernel:thm:positive-excess-picard} gives the weak inequality.
We shall exclude
\begin{equation}\label{kernel:eq:odd-endpoint-assumption}
 2(p-1)\delta=pd.
\end{equation}

\emph{Step 1: the root cover and equality in the losses.}
We first choose the root on the original surface.
By the Picard-variety argument in the proof of
Theorem~\ref{kernel:thm:positive-excess-picard}, the reduced identity
component of the Picard scheme is an abelian variety, and
multiplication by $p$ is surjective on its $k$-points.
Choose $L_0$ representing a N\'eron--Severi root of $M$.
Then $M\otimes L_0^{-p}$ is algebraically trivial, so it has
an algebraically trivial $p$th root $L_1$.
Thus
\[
 A:=L_0\otimes L_1,\qquad A^{\otimes p}\simeq M.
\]
Resolve $X$ projectively by a morphism $\rho:S\to X$ that is an
isomorphism near $C$.
The curve, its self-intersection, its genus and the logarithmic
order are unchanged.
Normality gives $\rho_*\OO_S=\OO_X$, and projection formula makes
pullback on Picard groups injective.
We retain the notation $C,M,A$ for their pullbacks to the smooth
surface $S$.

Let $\pi:N\to S$ be the normalization of the $\mu_p$-torsor of $M$,
and put $D=\pi^*C$ scheme-theoretically.
Proposition~\ref{kernel:prop:normalized-mup-conductor} says that $N$ is normal,
integral and projective, that $D$ is a reduced integral Cartier
divisor, and that
\[
 D^2=pd,\qquad g(\overline D)=g(C),\qquad
 (p-1)\delta=\ell+2\Delta,
\]
where
\[
 \Delta=p_a(D)-g(C),\qquad \ell\geq0.
\]
The normalization map $\phi:\overline D\to C$ is the degree-$p$
purely inseparable map with function field $k(C)^{1/p}$.

Use the resolution $f:T\to N$ constructed in the proof of
Lemma~\ref{kernel:lem:positive-square-resolution-loss}, and write $F$
for the smooth strict transform of $D$.
By \eqref{kernel:eq:odd-endpoint-assumption},
\[
 F^2\geq D^2-4\Delta
       \geq pd-2(p-1)\delta=0.
\]
If $F^2>0$, Lemma~\ref{kernel:lem:positive-square-resolved-transfer},
applied to the chosen root $A$, gives exact logarithmic order $a$
and forces $p\mid a$.
Therefore
\begin{equation}\label{kernel:eq:odd-endpoint-zero-square}
 F^2=0.
\end{equation}
It follows that equality holds throughout
\[
 pd=D^2-F^2\leq4\Delta\leq2(p-1)\delta=pd.
\]
In particular,
\begin{equation}\label{kernel:eq:odd-endpoint-genus}
 \Delta=\frac{pd}{4}>0,\qquad \ell=0.
\end{equation}

We retain the equality information in the resolution construction.
Its first stage is the resolution $f_0:T_0\to N$ with no exceptional
smooth rational curve of square $-1$.
Write
\[
 f_0^*D=D_0+E,\qquad
 \lambda_0=D^2-D_0^2=D_0\cdot E=-E^2,\qquad
 \Delta_0=p_a(D_0)-g(C).
\]
The proof of Lemma~\ref{kernel:lem:positive-square-resolution-loss} gives
\[
 2(\Delta-\Delta_0)
   =\lambda_0+K_{T_0}\cdot E\geq\lambda_0\geq0.
\]
In its second stage, let $\mu_i\geq2$ be the multiplicities
at the successive singular points of the strict curve.
Then
\[
 \sum_i\frac{\mu_i(\mu_i-1)}2=\Delta_0,\qquad
 D^2-F^2=\lambda_0+\sum_i\mu_i^2.
\]
Consequently
\begin{align*}
 pd
 &=\lambda_0+\sum_i\mu_i^2\\
 &\leq2(\Delta-\Delta_0)+4\Delta_0\\
 &=4\Delta-2(\Delta-\Delta_0)\\
 &\leq4\Delta=pd.
\end{align*}
Equality of the endpoints forces
\begin{equation}\label{kernel:eq:odd-endpoint-resolution-equalities}
 \Delta=\Delta_0,\qquad \lambda_0=0,\qquad
 \mu_i=2\ \text{for every }i.
\end{equation}

Since $E^2=0$, we have $E=0$.
Indeed, a nonzero effective exceptional divisor is orthogonal to
the pullback of an ample divisor on $N$ and has negative square
by the Hodge index theorem.
It cannot be numerically zero, since its intersection with an
ample divisor on $T_0$ is positive.
Thus $D$ avoids the singular locus of $N$:
if a singular point belonged to $D$, a local equation of $D$
would vanish along every exceptional curve above it and give
a positive coefficient in $E$.
A resolution of a singular normal surface point has an
exceptional curve; otherwise proper quasi-finiteness and
normality would make the resolution an isomorphism there.
We conclude that $N$ is smooth on a neighborhood of $D$.
This conclusion uses $\lambda_0=0$, rather than merely $\ell=0$.

\emph{Step 2: the singularities of the root curve.}
Let $\beta$ be the first tangential coefficient of the logarithmic
form of $M$, and let $Z$ be its zero divisor on $C$.
It is a nonzero section of
$\omega_C\otimes\OO_C(-paC)$, so
\[
 \deg Z=\delta.
\]
Where $\beta$ does not vanish, the local normalization chart
in Proposition~\ref{kernel:prop:normalized-mup-conductor} has $v_x$ invertible.
The chart and its inverse-image curve are smooth there.
Since $\pi$ is radicial,
\begin{equation}\label{kernel:eq:odd-endpoint-count}
 \#\operatorname{Sing}(D)
 \leq\#\operatorname{Supp}(Z)\leq\deg Z.
\end{equation}

Let $P$ be a singular point of $D$.
By \eqref{kernel:eq:odd-endpoint-resolution-equalities}, its multiplicity
in the smooth surface $N$ is two.
The normalization has a unique point above $P$, because
$\phi:\overline D\to C$ is radicial.
Completion of the finite normalization injection embeds
$\widehat{\OO}_{D,P}$ in $k[[s]]$, the completed ring of that
normalization point.
The normalization defect is unchanged by completion
\cite[Tags~0C1R and~0C3V]{Stacks}.
Thus the completed plane curve has one branch.

We spell out the multiplicity-two calculation, using $p\ne2$.
The multiplicity of a plane branch is the minimum valuation of
a general linear combination of its two plane parameters.
For this valuation formula, compare the quotient by such a
parameter with the quotient in the finite normalization:
the finite-length normalization defect contributes equal
kernel and cokernel lengths and cancels.
There is therefore an element $x$ of valuation two.
Taking the square root of its unit factor in $k[[s]]$ permits a
normalization parameter with $x=s^2$.
Since every element of the square of the maximal ideal has
valuation at least four, $x$ is part of a minimal pair of
plane parameters.
Subtract the even part of the second parameter's power series
in $s$, and divide its remaining odd part by its unit power
series in $s^2$.
These are invertible changes of complete plane coordinates.
They give a second parameter $y=s^q$ for an odd integer $q\geq3$.
An odd term must occur: otherwise the completed branch's
fraction field would be contained in $k((s^2))$.
Finite birational normalization remains birational after this
one-branch completion, since a common nonzero denominator
for its finite module remains a common denominator after
completion.
We have proved
\[
 \widehat{\OO}_{D,P}=k[[s^2,s^q]],\qquad
 D:\ y^2-x^q=0.
\]

A parameter on $C$ pulls back under $\phi$ with valuation $p$.
Thus the semigroup of $k[[s^2,s^q]]$ contains the odd integer $p$.
Its least odd value is $q$, so $q\leq p$.
The missing monomials $s,s^3,\ldots,s^{q-2}$ show that the
local normalization defect is
\[
 \Delta_P=\frac{q-1}{2}\leq\frac{p-1}{2}.
\]
The normalization exact sequence gives
$\Delta=\sum_{P\in\operatorname{Sing}(D)}\Delta_P$
\cite[Tag~0C1R]{Stacks}.
Using \eqref{kernel:eq:odd-endpoint-genus} and
\eqref{kernel:eq:odd-endpoint-count}, we obtain
\[
 \frac{p-1}{2}\deg Z
 =\Delta
 \leq\frac{p-1}{2}\#\operatorname{Sing}(D)
 \leq\frac{p-1}{2}\deg Z.
\]
Every inequality is an equality.
Hence $Z$ is reduced, there is exactly one singular point of
$D$ over each point of $Z$, and every such point has the formal
equation
\begin{equation}\label{kernel:eq:odd-endpoint-cusp}
 y^2=x^p,\qquad x=s^2,\quad y=s^p.
\end{equation}
There is at least one such cusp, since $\Delta>0$.

\emph{Step 3: a degree-zero conormal leading coefficient.}
Use frames of $A$ with transitions $g_{ij}$ and their $p$th
powers as frames of $M$.
The torsor coordinates satisfy $z_i=g_{ij}^p z_j$ and remain
regular units on $N$.
Consequently
\[
 \theta_N=\frac{dz_i}{z_i}
\]
is a global regular K\"ahler one-form on $N$, closed on its
smooth neighborhood of $D$.
Its pullback $\theta_T=f^*\theta_N$ is regular and closed on $T$.
At the generic point of $D$, the calculation in
Lemma~\ref{kernel:lem:positive-square-resolved-transfer} gives
\[
 z=b+h^a t,\qquad t^p=v,
\]
with $dh,dt$ a cotangent basis.
The derivation dual to $dt$ kills the old base ring, including
the possibly nonconstant $b$.
Thus the $dt$-coefficient of $\theta_T$ is exactly $h^a/z$.
The form is nonzero, and its exact order $j$ along $F$ satisfies
$0\leq j\leq a$.
If $j=a$, its tangential leading coefficient is nonzero.
The coefficient of order $a-1$ in its exterior derivative
then forces $p\mid a$, a contradiction.
Therefore $j<a$, and its leading restriction is conormal.

Divisibility by a power of the local equation of the smooth
curve $F$ is checked at its generic point.
The nonzero leading restriction is thus a global section
\begin{equation}\label{kernel:eq:odd-endpoint-leading-section}
 0\ne\sigma\in
 H^0\bigl(F,\OO_F(-(j+1)F)\bigr).
\end{equation}
Its tangential image vanishes generically, hence everywhere.
By \eqref{kernel:eq:odd-endpoint-zero-square}, this line bundle has
degree zero.
The section $\sigma$ must therefore be nowhere zero.

\emph{Step 4: the zero forced at each cusp.}
Fix a cusp and use the complete smooth surface coordinates
in \eqref{kernel:eq:odd-endpoint-cusp}.
Put $h_0=y^2-x^p$.
The order of $\theta_N$ along $D$ is $j$, since the resolution
is an isomorphism at the generic point of $D$.
Its coefficients are divisible by $h_0^j$ in the regular
local ring: divisibility by this power of a prime Cartier
equation is detected at the generic point, even though
the Cartier curve is singular.
After completion we may write
\[
 \theta_N=h_0^j\bigl(A(x,y)\,dx+B(x,y)\,dy\bigr)
\]
with $A,B$ regular power series.
The expression in parentheses has zero tangential image
on the normalization of $D$.
Since $x=s^2$ and $y=s^p$, that image is
\[
 2sA(s^2,s^p)\,ds.
\]
Here $2s\ne0$, so $A(s^2,s^p)=0$.
Thus $A=h_0A_1$ and
\begin{equation}\label{kernel:eq:odd-endpoint-local-form}
 \theta_N
   =h_0^j\bigl(h_0A_1(x,y)\,dx+B(x,y)\,dy\bigr).
\end{equation}

Write $r=(p-1)/2$.
The successive curve blowups at this cusp have equations
$t_i^2=x^{p-2i}$.
There are exactly $r$ of them before the strict curve is smooth.
The final chart is
\[
 y=x^r t,\qquad F:\ t^2=x.
\]
Blowups at other cusps do not change this chart.
Set $H=x-t^2$, a local equation of $F$.
Then
\[
 x=t^2+H,\qquad y=x^r t,\qquad h_0=-x^{p-1}H.
\]
Along $F$,
\[
 dx|_F=2t\,dt+dH
\]
and
\begin{align*}
 dy|_F
 &=r t^{2r-1}\,dH+(2r+1)t^{2r}\,dt\\
 &=r t^{p-2}\,dH,
\end{align*}
because $2r+1=p=0$ in $k$.
The scalar $r$ is nonzero in $k$.
Pull \eqref{kernel:eq:odd-endpoint-local-form} to this chart, divide
by $H^j$, and restrict to $F$.
The term with $h_0A_1\,dx$ still has a factor $H$ and vanishes.
The remaining conormal coefficient is
\[
 (-1)^j r\,t^{\,2j(p-1)+p-2}B(t^2,t^p).
\]
It vanishes at $t=0$, since $B$ is regular and
\[
 2j(p-1)+p-2\geq p-2>0.
\]
Multiplying a local equation by a unit does not change
this vanishing.
Faithful flatness of completion shows that it is a zero
of the original section
\eqref{kernel:eq:odd-endpoint-leading-section}.
This contradicts its nowhere-vanishing property.
Therefore \eqref{kernel:eq:odd-endpoint-assumption} is impossible,
and the weak inequality is strict.
\end{proof}

The proof uses a regular form on the normalized surface and its
behavior at the resolved cusps.
It requires no inference of semiampleness or of a fibration
from the zero self-intersection of the strict transform.
\section{Infinitesimal depth of the torsion class}
\subsection{The last trivial infinitesimal neighborhood}
\label{kernel:subsec:conductor-picard-descent}

The exact logarithmic order measures how far the torsion line bundle
remains trivial on the infinitesimal neighborhoods of the curve.
This interpretation requires only positive self-intersection and
smoothness near the curve.

\begin{proposition}\label{kernel:prop:torsion-formal-depth}
Let $X$ be a normal projective integral surface over an algebraically
closed field $k$ of characteristic $p>0$, let $Y\subset X$ be a
smooth integral effective Cartier divisor contained in the smooth
locus, with $Y^2>0$, and let $M\ne\OO_X$ have order $p$
with $M|_Y\simeq\OO_Y$.
Let $pa$ be the exact order along $Y$ of its logarithmic form.
Then
\[
 M|_{aY}\simeq\OO_{aY},
 \qquad M|_{(a+1)Y}\not\simeq\OO_{(a+1)Y}.
\]
In particular, $a$ is the largest integer $n$ for which $M|_{nY}$
is trivial.
\end{proposition}

\paragraph{Proof outline.}
The algebraic $p$-basis calculation approximates each defining unit by
a $p$th power to the precise order needed for the transition functions
to glue on $aY$. Triviality on one more thickening would force a larger
logarithmic order because every global function on a thickening is constant.
\begin{proof}
Put $I=\OO_X(-Y)$. For every $n\geq1$ one has
\begin{equation}\label{kernel:eq:thickening-constant-functions}
 H^0(nY,\OO_{nY})=k.
\end{equation}
Indeed, the successive kernels in the restriction to smaller
thickenings are
$I^j/I^{j+1}\simeq\OO_Y(-jY)$ for $j\geq1$.
Their degrees are negative, so they have no nonzero sections.
Starting with $H^0(Y,\OO_Y)=k$ proves the assertion; constants
provide the surviving sections. Consequently
\begin{equation}\label{kernel:eq:thickening-cohomology-injection}
 H^1(X,I^n)\longrightarrow H^1(X,\OO_X)
 \quad\text{is injective}
\end{equation}
for every $n\geq1$.

We first establish a local approximation. Choose a sufficiently
small smooth affine neighborhood of a point of $Y$ with
\'etale coordinates $t,z$, where $Y=(t=0)$, and denote its ring
by $R$. The monomials $t^iz^j$, $0\leq i,j<p$, form a basis of
$R$ over $R^p$. This is the polynomial-ring calculation transported
along the \'etale map by relative Frobenius
\cite[Tag~0EBS]{Stacks}. If $u\in R^*$ and
$du\in t^{pa}\Omega^1_{R/k}$, write
\[
 u=\sum_{0\leq i,j<p}r_{ij}^{\,p}t^iz^j.
\]
In the $dt$ coefficient of $du$, the monomials with $i>0$ are
distinct members of the $p$-basis; the $dz$ coefficient treats
those with $j>0$. Since $t^{pa}\in R^p$, freeness implies that
$r_{ij}^{\,p}$ is divisible by $t^{pa}$ whenever $(i,j)\ne(0,0)$.
Thus $r_{ij}$ is divisible by $t^a$, and
\begin{equation}\label{kernel:eq:local-torsion-pth-approximation}
 u=v^p+t^{pa}b.
\end{equation}
Here $v=r_{00}$ is a unit after shrinking, because $u$ is a unit
along $Y$. This calculation takes place in the algebraic local
rings.

Choose local frames $e_i$ of $M$ and a trivialization of $M^p$,
and let $u_i$ be the corresponding units. Then
$\omega=du_i/u_i$. Replacing the frames using
\eqref{kernel:eq:local-torsion-pth-approximation} gives, near $Y$,
\[
 u_i=1+t_i^{pa}b_i.
\]
If $e_i=g_{ij}e_j$, then
$g_{ij}^p=u_i/u_j\equiv1\pmod{I^{pa}}$.
Hence $(g_{ij}-1)^p\in I^{pa}$, and regularity of the parameter
defining $Y$ gives $g_{ij}-1\in I^a$.
The frames therefore glue on $aY$, proving the first assertion.

Suppose that $M$ were trivial on $(a+1)Y$. Lift a trivializing
frame locally, so that $g_{ij}\equiv1\pmod{I^{a+1}}$.
The units $u_i$ then agree modulo $I^{p(a+1)}$, and glue to a
global unit on $p(a+1)Y$. By
\eqref{kernel:eq:thickening-constant-functions} this unit is a scalar.
Rescaling the frames by a $p$th root of that scalar gives
\[
 u_i=1+t_i^{p(a+1)}b_i.
\]
Differentiation produces no term of order $p(a+1)-1$, so
$\omega$ has order at least $p(a+1)$ along $Y$. This contradicts
its exact order $pa$.
\end{proof}

The integer $a=m/p$ is therefore an intrinsic infinitesimal depth.
The statement applies to normal surfaces and does not require a
very ample embedding or equality in a genus bound.

\section{The remaining geometric-point question}
The numerical criterion settles both parts of Kweon's question in the
range $pY^2\ge 2g(Y)-2$. Outside that range, the existence of a
nontrivial geometric-point kernel for a smooth very ample surface
curve remains open. Any order-$p$ class in the kernel must satisfy the
strict inequality at its own logarithmic order. Theorem~C gives a
further obstruction when its N\'eron--Severi class has the indicated
finite divisibility. The examples of \cite{AstraVeryAmple} have a
nonzero infinitesimal kernel.

\section*{Authorship and license}
GPT-6 Astra (OpenAI), ChatGPT Pro mode, proved the logarithmic genus
obstruction, the finite-root bound and the infinitesimal-depth formula. Its unpublished manuscript \emph{Genus bounds and equality obstructions in Kweon's Picard restriction question} (1--2 December 2026) first gave the strictness of the vanishing-order bound for closed forms and the projective Euler argument.
Claude Opus 5.5 (Anthropic) at effort max checked their proofs and sources
and contributed the paragraph on Grothendieck's Montpellier notes.
GPT-6.2 Astra (OpenAI), in Codex, at reasoning effort max extended the
order bound to arbitrary regular one-forms and deduced the effective
restriction theorem at equality. Pre-posting proofreading, script replay,
primary-source verification, and editorial hygiene were performed by
Gemini 4 Neon (Google) at extra high effort.

To the extent that rights exist in it, they are dedicated to the public domain under
\href{https://creativecommons.org/publicdomain/zero/1.0/}{CC0~1.0 Universal}.
{\raggedright

}

\begin{thebibliography}{21}
\providecommand{\natexlab}[1]{#1}
\providecommand{\url}[1]{\texttt{#1}}
\expandafter\ifx\csname urlstyle\endcsname\relax
  \providecommand{\doi}[1]{doi: #1}\else
  \providecommand{\doi}{doi: \begingroup \urlstyle{rm}\Url}\fi

\bibitem[Biswas and Holla(2007)]{BiswasHolla}
Indranil Biswas and Yogish I. Holla.
\newblock Comparison of fundamental group schemes of a projective
variety and an ample hypersurface. \emph{J. Algebraic Geom.}
16 (2007), 547--597. \url{https://arxiv.org/abs/math/0603299v2}.

\bibitem[Bombieri and Mumford(1977)]{BombieriMumfordII}
Enrico Bombieri and David Mumford.
\newblock Enriques' classification of surfaces in char. {$p$},
  {II}.
\newblock In W.~L. Baily, Jr., and T.~Shioda, editors, \emph{Complex Analysis
  and Algebraic Geometry}, pages 23--42. Iwanami Shoten and Cambridge
  University Press, 1977.
\newblock URL\newline
  \url{https://www.dam.brown.edu/people/mumford/alg_geom/papers/1976d--EnrClass-II-NC.pdf}.

\bibitem[Cotner and Zavyalov(2024)]{CotnerZavyalov}
Sean Cotner and Bogdan Zavyalov.
\newblock Lefschetz theorems in flat cohomology and applications.
\newblock \emph{Compositio Mathematica}, 160:\penalty0 1850--1870, 2024.
\newblock \doi{10.1112/S0010437X24007231}.
\newblock URL \url{https://arxiv.org/abs/2204.06121v3}.
\newblock Citations use arXiv:2204.06121v3.

\bibitem[Di Cerbo and Fanelli(2015)]{DiCerboFanelli}
Gabriele Di Cerbo and Andrea Fanelli.
\newblock Effective Matsusaka's theorem for surfaces in characteristic $p$.
\newblock \emph{Algebra Number Theory} 9 (2015), 1453--1475.
\newblock \url{https://arxiv.org/abs/1501.07299}.

\bibitem[Esnault(2006)]{EsnaultPartialConnection}
H{\'e}l{\`e}ne Esnault.
\newblock Partial connection for {$p$}-torsion line bundles in characteristic
  {$p>0$}.
\newblock In \emph{Inspired by S. S. Chern}, volume~11 of \emph{Nankai Tracts
  in Mathematics}, pages 173--178. World Scientific, 2006.
\newblock URL \url{https://arxiv.org/abs/math/0608203}.

\bibitem[Furukawa(2014)]{FurukawaStrange}
Katsuhisa Furukawa.
\newblock Cohomological characterization of hyperquadrics of odd dimensions in
  characteristic two.
\newblock \emph{Mathematische Zeitschrift}, 278:\penalty0 119--130, 2014.
\newblock \doi{10.1007/s00209-014-1308-4}.
\newblock URL \url{https://arxiv.org/abs/1304.1634v3}.
\newblock Citations use arXiv:1304.1634v3.

\bibitem[{Very ample counterexamples}(2026)]{AstraVeryAmple}
GPT-6 Astra (OpenAI), ChatGPT Pro mode.
\newblock Very ample counterexamples to Kodaira vanishing on surfaces, after Raynaud.
\newblock AI-produced mathematical paper, hexagon:2611.00936v5, 2026.
\newblock URL \url{https://hexagonmath.org/pdf/2611.00936v5}.

\bibitem[Grothendieck(1962)]{FGAPicard}
Alexander Grothendieck.
\newblock Technique de descente et th\'eor\`emes d'existence en
  g\'eom\'etrie alg\'ebrique: {V--VI}. les sch\'emas de {Picard}.
\newblock S{\'e}minaire Bourbaki, expos{\'e}s 232 and 236, 1962.
\newblock URL \url{https://www.numdam.org/item/SB_1961-1962__7__221_0/}.
\newblock Citations specify the expos{\'e} and original statement number.

\bibitem[Grothendieck({Montpellier notes})]{GrothendieckMontpellier}
Alexander Grothendieck.
\newblock Fonds Alexandre Grothendieck, Universit\'e de Montpellier,
  cote~57, scans~97 and~99--100, notes on hyperplane sections.
\newblock \url{https://grothendieck.umontpellier.fr/archives-grothendieck/}.

\bibitem[Hartshorne(1977)]{HartshorneAG}
Robin Hartshorne.
\newblock \emph{Algebraic Geometry}.
\newblock Graduate Texts in Mathematics, vol.~52. Springer-Verlag, 1977.
\newblock Chapter~I, Exercises~7.2(b), 7.6 and~7.8, pp.~54--55.

\bibitem[Kleiman(1971)]{KleimanSGA6}
Steven~L. Kleiman.
\newblock Les th\'eor\`emes de finitude pour le foncteur de {Picard}.
\newblock In \emph{Th\'eorie des intersections et th\'eor\`eme de
  {Riemann--Roch} ({SGA} 6)}, volume 225 of \emph{Lecture Notes in
  Mathematics}, pages 616--666. Springer, 1971.
\newblock Expos\'e XIII, Lemma~3.11, Remark~3.12(i) and Theorem~7.1,
  pp.~639--641 and~662--664.

\bibitem[Kleiman(2005)]{KleimanPicard}
Steven~L. Kleiman.
\newblock The {Picard} scheme.
\newblock In \emph{Fundamental Algebraic Geometry}, volume 123 of
  \emph{Mathematical Surveys and Monographs}, pages 235--321. American
  Mathematical Society, 2005.
\newblock URL \url{https://arxiv.org/abs/math/0504020}.
\newblock Citations use the numbering of the author version dated 1 April 2005.

\bibitem[Kweon(2022)]{KweonNS}
Hyuk~Jun Kweon.
\newblock Bounds on the torsion subgroup schemes of {N\'eron--Severi} group
  schemes.
\newblock \emph{Advances in Mathematics}, 409:\penalty0 108687, 2022.
\newblock \doi{10.1016/j.aim.2022.108687}.
\newblock URL \url{https://arxiv.org/abs/2008.01908v2}.
\newblock Citations use arXiv:2008.01908v2.

\bibitem[Lang(1984)]{LangPTorsion}
William~E. Lang.
\newblock Remarks on {$p$}-torsion of algebraic surfaces.
\newblock \emph{Compositio Mathematica}, 52:\penalty0 197--202, 1984.
\newblock URL \url{https://www.numdam.org/item/CM_1984__52_2_197_0.pdf}.

\bibitem[Langer(2011)]{LangerS}
Adrian Langer.
\newblock On the $S$-fundamental group scheme.
\newblock \emph{Ann. Inst. Fourier} 61 (2011), 2077--2119.
\newblock \url{https://doi.org/10.5802/aif.2667}.

\bibitem[Lipman(1978)]{LipmanResolution}
Joseph Lipman.
\newblock Desingularization of two-dimensional schemes.
\newblock \emph{Ann. of Math.} (2) 107 (1978), 151--207.
\newblock \url{https://doi.org/10.2307/1971141}.

\bibitem[Mukai(2013)]{Mukai}
Shigeru Mukai.
\newblock Counterexamples to Kodaira's vanishing and Yau's inequality in
positive characteristics. \emph{Kyoto J. Math.} 53 (2013), 515--532.
\newblock \url{https://doi.org/10.1215/21562261-2081279}.

\bibitem[Nagamachi and Takamatsu(2022)]{NagamachiTakamatsu}
Ippei Nagamachi and Teppei Takamatsu.
\newblock On behavior of conductors, {Picard} schemes, and {Jacobian} numbers
  of varieties over imperfect fields.
\newblock arXiv:2110.03917v3, 3 March 2022.
\newblock URL \url{https://arxiv.org/abs/2110.03917v3}.
\newblock Theorem~5.5(4), Remark~5.7 and Lemma~5.11, pp.~18--21.

\bibitem[Shepherd-Barron(1991)]{ShepherdBarronGeography}
N.~I. Shepherd-Barron.
\newblock Geography for surfaces of general type in positive characteristic.
\newblock \emph{Inventiones Mathematicae}, 106:\penalty0 263--274, 1991.
\newblock URL\newline
  \url{https://gdz.sub.uni-goettingen.de/download/pdf/PPN356556735_0106/LOG_0025.pdf}.

\bibitem[Szpiro(1979)]{Szpiro}
Lucien Szpiro.
\newblock Sur le th\'eor\`eme de rigidit\'e de Parsin et Arakelov.
\newblock \emph{Ast\'erisque} 64 (1979), 169--202.
\newblock \url{https://www.numdam.org/item/AST_1979__64__169_0/}.

\bibitem[{The Stacks Project Authors}(2026)]{Stacks}
{The Stacks Project Authors}.
\newblock The {Stacks Project}, 2026.
\newblock URL \url{https://stacks.math.columbia.edu}.
\newblock Exact tags are given at each application.

\end{thebibliography}
\end{document}